\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{18,56,106}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Youran Zou},pdftitle={Pinned distances in the plane with a polylogarithmic loss}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\I}{\mathcal I}
\newcommand{\F}{\mathcal F}
\newcommand{\er}{\mathcal R}
\newcommand{\ang}[1]{\left\langle #1\right\rangle}

\newcommand{\inftyind}{\mathbf 1_{\infty}}
\newcommand{\llog}{\log^+}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\stp}{\mathrm{stop}}
\newcommand{\fine}{\mathrm f}
\newcommand{\tail}{\mathrm{tail}}
\newcommand{\shortc}{\mathrm{short}}
\newcommand{\hc}{\lambda_{\mathrm h}}
\newcommand{\rc}{\lambda_{\mathrm r}}
\newcommand{\scut}{\lambda_{\mathrm s}}
\newcommand{\op}{\bar\jmath}

\allowdisplaybreaks[1]
\newcommand{\guide}[1]{\par\addvspace{.65\baselineskip}\noindent
  {\color{ink}\bfseries #1}\enspace\ignorespaces}
\newcommand{\route}[3]{\noindent\makebox[.085\linewidth][l]{\ref{#1}}%
 \parbox[t]{.82\linewidth}{\hyperref[#1]{\textbf{#2}}\\#3}%
 \hfill\pageref{#1}\par\smallskip}
\makeatletter
\def\ps@reading{\def\@oddhead{\small\color{ink}\itshape Pinned distances in the plane\hfil\small\thepage}%
 \let\@evenhead\@oddhead\def\@oddfoot{}\def\@evenfoot{}}
\makeatother
\begin{document}
\title{\vspace{-2.5em}\color{ink}\bfseries Pinned distances in the plane\\with a polylogarithmic loss}
\author{Youran Zou\\\small University College London}
\date{22 December 2026}
\maketitle
\begin{abstract}
Fix a point in a finite planar set and count the distinct positive
distances from it to the other points. We present a candidate proof that the
average of this count over all $n$ choices of the point is at least
$cn/(\log(2n))^A$ for absolute constants $c,A>0$ and $n\ge2$.
The exponent $A$ is unspecified. This does not establish the sharp
$1/2$ exponent in Erd\H{o}s Problem~\#604.

The proof assigns weight $\sqrt{k}$ to a circle containing $k$ targets
about a given pin. We seek smaller sets that retain enough pairs of
points without increasing the total weight per pair by much. We use
the arithmetic partitions of the weak pinned distance theorem to
construct the restrictions. An evaluation determinant controls pairs
that are close in both coordinates at the same place. Comparing pins
on a common perpendicular bisector then lets us apply the restrictions
repeatedly.
\end{abstract}
\section{Introduction}
Let $P$ consist of $n\ge2$ points in the real plane. Fix a point $x\in P$,
called the \emph{pin}. Draw a circle about $x$ through each of the other
points, keeping just one copy of each circle. Their number is
\[
       D_x(P)=\#\{|x-y|:y\in P\setminus\{x\}\}.
\]
Erd\H{o}s asked whether some pin always determines
$\gg n/\sqrt{\log n}$ distances~\cite{Bloom}. The square grid shows
that this order of magnitude would be sharp. We study the average of
$D_x(P)$ over the pins. A distance occurring at several pins counts
once at each of them. Guth and Katz~\cite{GK} proved a lower bound of
$\gg n/\log n$ for the union of the distance sets. The size of that
union alone gives little control over how many distances occur at a
single pin.

\guide{Why a square root?}
For $y\ne x$, let
\[
   k_P(x,y)=\#\{z\in P:|x-z|=|x-y|\}.
\]
This counts all targets on the circle through $y$, including $y$.
Give each ordered pair of distinct points the same probability, and
denote this law by $\pi_P$. Our main estimate concerns
\[
                 g(P)=\E_{\pi_P} k_P(x,y)^{-1/2}.
\]
A circle with $k$ targets contributes $k/\sqrt{k}=\sqrt{k}$ to the
unnormalized sum. For example, four targets on one circle contribute
two, while four targets at different distances contribute four.
The square root lets us control the cost of splitting a circle by
counting pairs of targets separated by the split.

\begin{theorem}\label{thm:main}
There are absolute constants $c,C>0$ such that every set $P\subset\R^2$
of $n\ge 2$ points satisfies
\[
                        g(P)\ge c(\log(2n))^{-C}.
\]
\end{theorem}

Writing $D_{(1)}\le\cdots\le D_{(n)}$ for the pinned counts in increasing
order, we obtain a lower bound at each rank.
\begin{corollary}\label{cor:mean}
With $C$ as in Theorem~\ref{thm:main},
\[
 \frac1n\sum_{x\in P} D_x(P)\gg\frac{n}{(\log(2n))^{2C}},
 \qquad
 D_{(m)}\gg\frac{m}{(\log(2m))^{2C}}\quad(2\le m\le n).
\]
In particular, given $L>0$, at most $O(n/(\log(2n))^L)$ pins fail
to satisfy the bound $D_x(P)\gg n/(\log(2n))^{2C+L}$.
\end{corollary}
\begin{proof}
For each fixed $x$ the $k$ targets at any one positive distance
contribute $k\cdot(1/k)=1$. Consequently
\[
  D_x(P)=\sum_{y\ne x}\frac{1}{k_P(x,y)},\qquad
  \frac{\sum_x D_x(P)}{n(n-1)}=\E_{\pi_P} k_P^{-1}\ge g(P)^2.
\]
Apply the mean estimate to a set of $m$ pins with the lowest counts.
Restriction can only decrease the count at each of them. Thus the
average on this smaller set is at most $D_{(m)}$, giving the rank
bound. For the last assertion take $m=\lceil n/(\log(2n))^L\rceil$
for sufficiently large $n$. All ranks from $m$ onwards satisfy the
claimed estimate since $\log(2m)\le\log(2n)$.
\end{proof}

\guide{Relation to the weak theorem.} OpenAI~\cite[Theorem~1.1 and Corollary~1.2]{weak} proved that for every fixed $s>0$
the proportion of ordered pairs with $k_P(x,y)\ge n^s$ tends to zero uniformly
over $P$. In particular, for each fixed $\eps>0$ all but $o(n)$ pins
determine at least $n^{1-\eps}$ distances.
Corollary~\ref{cor:mean} gives a polylogarithmic loss in the latter assertion.
Theorem~\ref{thm:main} estimates a negative moment, so it does not by itself give
an upper bound tending to zero for the proportion of pairs with large multiplicity.
The proof leaves open the exponent $1/2$ in the question of Erd\H{o}s.

\subsection{Idea of the proof}
\guide{What a restriction must preserve.}
Call the targets at a single positive distance from a pin a \emph{shell},
with the pin understood. When we pass to $U\subseteq P$, a shell
disappears if its pin is lost. Otherwise its contribution changes
from $\sqrt{k}$ to $\sqrt{k'}$, where $k'$ targets survive.
The denominator of $g$ changes as well, from $n(n-1)$ to
$|U|(|U|-1)$. Thus keeping very few pairs can make $g(U)$ large even
when the sum of the square roots decreases.

Suppose the theorem fails. Section~\ref{sec:extremal} chooses $P$ so
that $g(U)/g(P)$ tends to infinity uniformly for
$2\le |U|\le n^{19/20}$. Our goal is to make this impossible by
restricting $P$ in many ways. We weight each final set by the fraction
of ordered pairs it retains. We shall prove two estimates for the
resulting integrals in Section~\ref{sec:stop}.
\begin{itemize}
\item By~\eqref{eq:cross}, the sets that reach the size threshold
carry total pair mass at least $1-o(1)$.
\item The integral of $g(U)$ with this pair weight is $O(g(P))$.
Indeed, the pair weight cancels the denominator $|U|(|U|-1)$,
so it suffices to control the sum of the square roots.
\end{itemize}
The extremal choice of $P$ forces the second integral divided by $g(P)$
to diverge. This is the contradiction in~\eqref{eq:lowerend}.

\guide{Why the targets must stay together.}
Suppose a cell contains the pin and a fraction $p$ of the targets
under consideration. The relative cost is $\sqrt p$, whereas the
retained fraction of legs from that pin is $p$. The difference
vanishes at $p=0,1$. In between, we use
$\sqrt p-p\le\sqrt{p(1-p)}$. Two independent uniform targets fall
on opposite sides of the cell with probability $2p(1-p)$.
Sections~\ref{sec:rows}--\ref{sec:thin} therefore bound how often a cell containing the pin separates its targets.

\guide{Why a single partition of each shell suffices.}
We remove a small collection of pin--target pairs and divide the
surviving targets of each shell into at most two parts. This costs
a factor of at most $\sqrt2$ once. Proposition~\ref{prop:contract}
then applies to \emph{every subset} of a part. At the next restriction
we simply use the targets that remain. Paying the splitting cost
again at each step would lose control of the final integral.

\guide{How the arithmetic enters.}
Following~\cite[\S\S3--5]{weak}, write each point as a complex
number $z$. The squared distance between $z$ and $w$ is the product
$(z-w)(\bar z-\bar w)$.
For two targets on the same shell these products agree. This has
two uses. First, closeness to the pin in one coordinate constrains
closeness in the other. Second, if the targets are fixed, subtraction
gives an affine equation for the pin. The first observation gives a way to restrict a
shell. The second lets us count how often the same
pair of targets can cause trouble at different pins.

The main difficulty is that these two observations give little control
when the targets are themselves close in both coordinates. We use the
determinant in Section~\ref{sec:det} to count such pairs, then the
bisector argument in Section~\ref{sec:shell} to control their effect
on the shells.

\medskip
\noindent{\large\bfseries Notation used across sections}\par
\smallskip
\begingroup
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabular}{@{}p{.245\linewidth}@{\hspace{.025\linewidth}}p{.725\linewidth}@{}}
\hline
$P,\ P',\ Q$ & The extremal set, the labels left after removing curves,
and the labels kept for the iteration.\\
$x_e,\ F_e,\ k_e$ & Pin, target set and number of targets of shell $e$.\\
$\pi_U,\ \omega$ & Uniform law on distinct ordered pairs in $U$,
and the law on shells proportional to $\sqrt{k_e}$.\\
$C,\ a,\ \widetilde C$ & A cell occurrence, its relative size $|C|/n$,
and, for a fine cell, the subset retained after thinning.\\
$\I,\ \mu,\ \nu$ & Occurrence measure, its rescaling by $1/V$, and
the probability obtained by weighting $\mu$ by $\pi(C^2)$.\\
$\F,\ \beta,\ \sigma$ & Fine occurrences, their $\nu$-mass,
and $\mu$ restricted to $\F$ and divided by $\beta$.\\
$K_{\fine},\ J$ & Overlap in fine cells and overlap in both coordinates
at the same place, respectively.\\
$\dist_x(y,z)$ & Measure of fine cells containing $x$ and exactly
one of $y,z$.\\
$U_j,\ \tau$ & Intersection after $j$ restrictions and stopping step.\\
\hline
\end{tabular}
\endgroup
\clearpage
\pdfbookmark[1]{Guide to the proof}{proofguide}
\section*{Guide to the proof}
The section numbers and headings below link to the argument.
For a first reading, start with the restriction identity~\eqref{eq:shell},
then compare the one-step bound~\eqref{eq:contract} with the final
lower bound~\eqref{eq:lowerend}.

\medskip
\route{sec:extremal}{Choosing the point set}{Why must the moment grow on smaller sets?
Which distance equalities survive specialization?}
\route{sec:overlap}{Measuring overlap}{A correction for cells containing more than half
the labels makes the overlap additive in the two endpoints.}
\route{sec:comparison}{Changing the list of pins}{Compare the pins on different
perpendicular bisectors to force a positive mass of small cells.}
\route{sec:quantile}{Choosing a scale}{A quantile fixes the size decrease. Three cutoffs give the different accuracies needed later.}
\route{sec:det}{Bounding simultaneous proximity}{A single evaluation determinant records clusters at every depth in both coordinates.}
\route{sec:rows}{Finding the exceptional pairs}{Outside a small set of pairs, the overlap in fine cells is almost constant.}
\route{sec:shell}{Splitting each shell once}{Control bases with many pins, then group the surviving targets into at most two parts.}
\route{sec:thin}{Restricting one part}{Thin the cells so that the separation estimate controls the cost of the square root.}
\route{sec:stop}{Stopping the restrictions}{Compare the surviving pair mass with the total cost of all restricted shells.}
\route{sec:curve}{The low-degree case}{This separate geometric argument justifies the
removal of curves in Section~\ref{sec:extremal}.}

\medskip
\noindent\begin{minipage}[c]{.655\linewidth}\raggedright
\textbf{Reading a shell.}
For distinct targets $y,z$ at the same distance from $x$, the ordered
pair $(x,y)$ is a \emph{leg} and $(y,z)$ is a \emph{base}. The
\emph{shell} includes the pin $x$ and all targets at this distance.
A leg specifies its shell uniquely. A base can have many pins, all
on the perpendicular bisector of $yz$ (dotted).
\end{minipage}\hfill
\begin{minipage}[c]{.33\linewidth}
\centering\setlength{\unitlength}{1pt}
\begin{picture}(120,95)
\color{ink!48!black}
\qbezier(94,47)(94,63.57)(82.28,75.28)
\qbezier(82.28,75.28)(70.57,87)(54,87)
\qbezier(54,87)(37.43,87)(25.72,75.28)
\qbezier(25.72,75.28)(14,63.57)(14,47)
\qbezier(14,47)(14,30.43)(25.72,18.72)
\qbezier(25.72,18.72)(37.43,7)(54,7)
\qbezier(54,7)(70.57,7)(82.28,18.72)
\qbezier(82.28,18.72)(94,30.43)(94,47)
\qbezier[38](0,47)(58,47)(116,47)
\color{ink}\linethickness{.8pt}
\qbezier(54,47)(66,63)(78,79)
\qbezier(54,47)(66,31)(78,15)
\color{black}\put(78,15){\rule{.7pt}{64pt}}
\put(52,45){\rule{4pt}{4pt}}\put(76,77){\rule{4pt}{4pt}}\put(76,13){\rule{4pt}{4pt}}
\put(43,36){$x$}\put(84,81){$y$}\put(84,8){$z$}
\end{picture}
\end{minipage}

\clearpage
\guide{Conventions and notation.}
All logarithms are natural. Constants in $\ll$, $\gg$ and $O(\cdot)$ are absolute
unless a dependence is specified. For a finite set $U$ we write $\E_U$ for
the uniform mean over its members. For $|U|\ge2$ we write
$\pi_U(B^2)=|U\cap B|(|U\cap B|-1)/(|U|(|U|-1))$.
Expressions weighted by the mass of ordered distinct pairs in a set
of size less than two are taken as zero. We write $s_+=\max(s,0)$.
\section{An extremal set and its algebraic coordinates}\label{sec:extremal}
We first record the consequences of making the negative moment small
relative to the size of the set. We also arrange that low-degree polynomials
cannot vanish on too much of the set. The latter condition will be
needed only in Section~\ref{sec:det}.

\subsection{Restriction to subsets}
Suppose Theorem~\ref{thm:main} fails. Writing $t(P)=-\log g(P)$,
we can take a sequence of starting sets $P_0$ and numbers $A\to\infty$ with
\[
              t(P_0)-A\log(10+\log |P_0|)\longrightarrow\infty .
\]
Among the subsets of $P_0$ of size at least two choose $P$ maximizing
$t(P)-A\log(10+\log |P|)$. For the rest of the proof write
\[
 n=|P|,\qquad u=\log n,\qquad g=g(P),\quad t=-\log g,\qquad \pi=\pi_P.
\]
Then $u\to\infty$ and, from now on,
\begin{equation}\label{eq:ext}
 A\log(10+u)\le t\le u/2,\qquad
 \frac{g(U)}{g}\ge
 \left(\frac{10+u}{10+\log|U|}\right)^A
 \quad(U\subset P,\ |U|\ge2).
\end{equation}
Indeed $k_P\le n-1$ gives the upper bound on $t$.

\begin{definition}\label{def:shell}
A \emph{shell} $e$ consists of a pin $x_e$ and the set $F_e$ of all targets
at one positive distance from $x_e$ in $P$. Write $k_e=|F_e|$.
We call $(x_e,y)$ a leg for $y\in F_e$. If $y,z\in F_e$ are distinct,
the pair $(y,z)$ is a base and $x_e$ is a pin of that base.
\end{definition}

The numerator $n(n-1)g$ equals $\sum_e\sqrt{k_e}$.
Deleting one pin removes all its shells and can only reduce the other
summands. By~\eqref{eq:ext} the decrease is at most
$[n(n-1)-(n-1)(n-2)]g$. In particular
\begin{equation}\label{eq:delete}
 D_x(P)\le\sum_{e:x_e=x}\sqrt{k_e}\le 2(n-1)g
 \qquad(x\in P).
\end{equation}
Which shell law should we use? To count pairs, we choose a leg
uniformly, giving mass
$k_e/[n(n-1)]$ to $e$. To compare moments, we weight each shell
by its contribution to the numerator of $g$. This gives the probability
\[
                       \omega(e)=\frac{\sqrt{k_e}}{n(n-1)g}.
\]
For $C\subset P$, the shells in $C$ are exactly the nonempty restrictions
of shells with pin in $C$. Thus
\begin{equation}\label{eq:shell}
 \pi(C^2)\frac{g(C)}{g}
    =\E_\omega\ind_C(x_e)\sqrt{\frac{|F_e\cap C|}{k_e}} .
\end{equation}
The conventions in Section~1 apply also when $|C|<2$.
To read~\eqref{eq:shell}, multiply through by $n(n-1)g$.
On both sides a shell whose pin lies in $C$ contributes precisely
$\sqrt{|F_e\cap C|}$. All other shells contribute zero.

\subsection{Avoiding low-degree curves}
Take $\kappa=10^{-4}$. By Theorem~\ref{thm:curve} in the appendix,
a real planar set of $m$ points on the zero set of one nonzero real polynomial
of degree at most $m^{1/200}$ has a pin determining $\gg m$ distances
for all sufficiently large $m$. We allow reducible polynomials here.

Successively remove the points on any real polynomial curve of degree
at most $n^\kappa$ containing more than $n^{1-2\kappa}$ remaining points.
There are fewer than $n^{2\kappa}$ removals. Their union lies on a curve
of degree at most $n^{3\kappa}$, by taking the product of the polynomials.
If the removed set had size $m\gg n$ on a subsequence, then
$n^{3\kappa}\le m^{1/200}$ there, contradicting~\eqref{eq:delete}.
The remaining set $P'$ therefore has size $n-o(n)$.
We continue to use the original $P$ for all shell and partition data.

\subsection{Split coordinates}
For real coordinates $(a_x,b_x)$ the differences in the two lists
$a_x+ib_x$ and $a_x-ib_x$ have product $|x-y|^2$ on the pair $x,y$.
We use the algebraic realization of this observation as in
\cite[\S3.1]{weak}, with an additional rank condition.

We may take injective lists $Z_1=Z,Z_2=W:P\to K_0$ in a number field
$K_0$ containing $i$, with
\begin{equation}\label{eq:product}
          (Z_y-Z_{x_e})(W_y-W_{x_e})=T_e\ne0
                    \qquad(y\in F_e).
\end{equation}
Here and below $Z_x=Z(x)$, $W_x=W(x)$. Moreover, we may require
\begin{equation}\label{eq:unisolvent}
   \#\{x\in P': f(Z_x,W_x)=0\}\le n^{1-2\kappa}
   \quad(0\ne f\in K_0[X,Y],\ \deg f\le n^\kappa).
\end{equation}
To see this, use the two complex lists before specialization.
Their change from the real coordinates is invertible over $\C$.
A nonzero complex polynomial vanishing on a subset would yield a nonzero
real polynomial of at most the same degree vanishing there, by taking
a real or imaginary part in the real coordinates. Consequently the
evaluation matrix of all monomials of degree at most $\lfloor n^\kappa\rfloor$
has full column rank on every subset of $P'$ of size greater than
$n^{1-2\kappa}$. On each such subset choose a nonzero maximal minor.

Impose~\eqref{eq:product}, injectivity, and nonvanishing of the chosen
minors. These are finitely many polynomial equations over $\overline{\Q}$
after adjoining inverses for the nonzero quantities. The system has a
solution over $\C$, so the weak Nullstellensatz gives a solution over
$\overline{\Q}$. The coordinates generate a number field after adjoining $i$.
The shells in~\eqref{eq:shell} always refer to the real set.
We need only the original equalities in~\eqref{eq:product}, even if new ones
arise after specialization.

Independent affine changes with nonzero slopes in the two lists preserve
\eqref{eq:unisolvent} and multiply all $T_e$ by the same nonzero constant.
We will make such changes to control the heights of the coordinates.
\section{Arithmetic partitions and small cells}\label{sec:overlap}
We use the partitions and overlap identity of
\cite[\S3, Lemmas~3.1--3.2 and (3.6)]{weak}. We first specify the
normalization, since we need bounds uniform over all labels and over
the degree of $K_0$. We then relate the cell sizes to the growth of
$g(U)$ in~\eqref{eq:ext}.

\subsection{Partitions at all places}
For a place $v$ of $K_0$ use the usual absolute value at infinity
and the extension of $|p|_p=p^{-1}$ above the rational prime $p$.
Put $\sigma_v=[(K_0)_v:\Q_{v_0}]/[K_0:\Q]$, where $v_0$ is the place
below $v$. Thus the weights at infinity sum to one.
For $b\in K_0^\times$ the product formula and the absolute logarithmic
height read
\begin{equation}\label{eq:pf}
  \sum_v\sigma_v\log|b|_v=0,\qquad
  h(b)=\sum_v\sigma_v\llog |b|_v
      =\tfrac12\sum_v\sigma_v\big|\log|b|_v\big|.
\end{equation}
We use $h(0)=0$, $h(ab)\le h(a)+h(b)$, $h(1/b)=h(b)$ and
$h(a+b)\le h(a)+h(b)+\log 2$, which follow from these formulas
and the local triangle inequalities.

\begin{construction}[{\cite[\S\S3.1--3.3]{weak}}]\label{con:grid}
Fix a place and a coordinate $j\in\{1,2\}$.
For different labels $x,y$ put $i_j(x,y)=-\log|Z_j(x)-Z_j(y)|_v$.
At a finite place let $d_j=i_j$. At an infinite place choose a nested
family of square grids in $\C$, independently for the two coordinates.
The grids have a common uniform orientation and side lengths $e^\xi 2^l$,
$l\in\Z$, with $\xi$ uniform in $[0,\log 2)$ independently of the angle.
The shift is uniform modulo the side length in both axes at $l=0$.
At each coarser scale lift it uniformly among the four compatible
shifts, and at finer scales reduce it modulo the side length.
Use half-open squares. Let $d_j(x,y)$ be minus the logarithm of the
smallest side for which $x,y$ share a square. In all cases set
$d_j(x,x)=+\infty$.

At level $s\in\R$ the \emph{actual} cells are the equivalence classes
for $d_j(x,y)\ge s$. Write $C_j(x,s)$ for the cell of $x$.
If a cell has size greater than $n/2$, call it the giant $G_j(s)$.
To form the \emph{transformed} cells replace the giant, when present,
by its complement and keep every other cell. We retain both occurrences
when this duplicates a cell.
\end{construction}

The grids are independent of any choice of labels in the proof.
Write $\inftyind$ for the indicator of an infinite place and
$\Delta_j=d_j-i_j$ off the diagonal. By \cite[Lemma~3.1]{weak},
all these differences are finite almost surely. They vanish at finite
places, and at infinity their common distribution is independent of
the pair, with
\begin{equation}\label{eq:grid}
       \Delta_j\le\log\sqrt2,\qquad
       \Pr(|\Delta_j|>s)\ll e^{-c s}\quad(s\ge0)
\end{equation}
for an absolute $c>0$. We also use covariance of the partitions under a
similarity $z\mapsto b z+c$ in either list. The logarithmic level shifts
by $-\log|b|_v$. At infinity the angle remains uniform, the logarithmic
phase is translated modulo $\log 2$, and the compatible shifts retain
their joint law. Indeed any finite collection of shifts is determined
by its uniform shift at the coarsest of its scales.

Write $\ang{H}=\sum_v\sigma_v\E_{\rm grids} H$ and let $\I$ denote
the measure on occurrences defined by
\[
       \int f\,d\I
       =\ang{\sum_{j=1}^2\int_{\R}\sum_{C} f(C)\,ds},
\]
where the sum is over the transformed cells at the indicated coordinate
and level. An integrand can depend on the entire occurrence, including
the place and grids. We use the size $a=a_C=|C|/n$.

\begin{definition}\label{def:length}
Let $M_j$ be the supremum of the levels with a giant in coordinate $j$.
Define
\[
 S_j(x)=\int_{s<M_j}\ind_{\{x\notin G_j(s)\}}\,ds,\qquad
 L_j(x,y)=\int_\R \sum_C \ind_C(x)\ind_C(y)\,ds
                  \quad(x\ne y).
\]
Put $S=S_1+S_2$, $S^*(x)=\ang{S(x)}$, $A_0=\E_P S^*(x)$ and
\[
 L^*(x,y)=\ang{L_1(x,y)+L_2(x,y)},\qquad
 V=\E_\pi L^*(x,y)=\int\pi(C^2)\,d\I .
\]
\end{definition}

For fixed grids, let $m_j(x)=M_j-S_j(x)$. By nesting this is the
last level of membership of $x$ in a giant, up to endpoints. In particular
\begin{equation}\label{eq:lowerdepth}
 d_j(x,y)\ge\min\{m_j(x),m_j(y)\}=M_j-\max\{S_j(x),S_j(y)\}.
\end{equation}
The local identity and its integrated form
\cite[Lemma~3.2 and (3.6)]{weak} are
\begin{align}
 d_j(x,y)&=M_j+L_j(x,y)-S_j(x)-S_j(y),\label{eq:local}\\
 L^*(x,y)&=V+S^*(x)+S^*(y)-2A_0\qquad(x\ne y).\label{eq:add}
\end{align}
In~\eqref{eq:local} the correction terms arise by expanding the indicator
of the giant using its complement. In~\eqref{eq:add} the integral of
$d_1+d_2$ is constant on distinct pairs by~\eqref{eq:pf} and the common
error law. All quantities in Definition~\ref{def:length} are finite after
integration. Indeed the relevant levels lie between the extreme distinct-pair
depths, and at all but finitely many finite places these depths are zero.
Diagonal values of $L_j$ are never used.

\subsection{Uniform height estimates}
We first bound the mean length lost to the giant. For a uniform leg,
the other targets of its shell give a way of comparing this length
at two different labels.

\begin{lemma}\label{lem:meanheight}
For all sufficiently large $n$ in~\eqref{eq:ext}, $A_0+1\ll V$.
\end{lemma}
\begin{proof}
At each infinite place the first dyadic partition with no giant contains
a child of the preceding giant of size at least $n/8$. It persists for
a level interval of length $\log 2$. Thus $V\gg 1$.
Averaging~\eqref{eq:add} over $y\ne x$ gives
\[
  0\le V+\frac{n-2}{n-1}(S^*(x)-A_0).
\]
Since $S^*-A_0$ has mean zero, it follows that
$\E_P(S^*-A_0)_+\le 2V$.

Choose a shell $e$ by a uniform leg. Given $e$, take independent uniform
$Y,Y'\in F_e$. Each target separately is uniform on $P$.
At the current place let $h_e=-\log|T_e|_v$, so that
\begin{equation}\label{eq:he}
       i_1(x_e,y)+i_2(x_e,y)=h_e\qquad(y\in F_e).
\end{equation}
By~\eqref{eq:local}, the difference $S(Y)-S(Y')$ is the difference
of the two leg overlaps $L_1+L_2$ minus the corresponding difference
of the errors $\Delta_1+\Delta_2$. The integrated mean absolute
difference is at most $2V+O(1)$. Consequently
\begin{equation}\label{eq:min}
     \ang{\E\min(S(Y),S(Y'))}\ge A_0-V-O(1).
\end{equation}

For the reverse bound, the minimum of two sums of two nonnegative numbers
is at most the sum of all four pairwise minima. Integrate these minima
over their positive level sets. The set $\{x:S_j(x)>s\}$ is the
complement of $G_j(M_j-s)$ for almost every $s>0$.
Conditional independence of $Y,Y'$ and $(a+b)^2\le2(a^2+b^2)$ therefore give
\[
    \ang{\E\min(S(Y),S(Y'))}
       \le 2\int_{\rm complements}\E_e p_e^2\,d\I,
                     \qquad p_e=\frac{|F_e\cap C|}{k_e}.
\]
Here $e$ still has law $k_e/[n(n-1)]$. Separate the diagonal by
$p_e^2\le\ind_{\{k_e\ge2\}}\pi_{F_e}(C^2)+p_e/k_e$.
The contribution of the second term before the factor two is
\[
     \E_\pi \frac{S^*(Y)}{k_e}\le A_0 g+2V .
\]
For the first term extend the integral to all occurrences. Averaging
\eqref{eq:add} on distinct targets of $F_e$ gives the upper bound
\[
   (V-2A_0)\Pr(k_e\ge2)+2\E[\ind_{\{k_e\ge2\}}S^*(Y)]
                 \le V+2A_0 g,
\]
since $\Pr(k_e=1)\le g$. By~\eqref{eq:min},
$A_0\le 7V+6A_0g+O(1)$. Now $g\to0$ and $V\gg1$.
\end{proof}

\guide{Two measures on cells.}
Counting each
occurrence with its length in the level parameter gives $\I$.
Weighting this length by the chance that a uniform distinct pair lies
in the cell gives total mass $V$ by Definition~\ref{def:length}.
Only the latter weighting becomes a probability on division by $V$.
The normalization below will also let us bound the heights for every label. Put
\[
 d\mu=V^{-1}d\I,\qquad d\nu=\pi(C^2)\,d\mu,\qquad
 \delta_x=\frac{S^*(x)-A_0}{V}.
\]
Thus $\nu$ is a probability and the normalized overlap of a distinct pair is
\begin{equation}\label{eq:kernel}
 K(x,y)=\int\ind_C(x)\ind_C(y)\,d\mu=1+\delta_x+\delta_y .
\end{equation}

\begin{lemma}\label{lem:height}
After separate affine changes in the two coordinates we have
\begin{equation}\label{eq:height}
 1+\ang{|M_1|+|M_2|}
       +\max_x\big(S^*(x)+h(Z_x)+h(W_x)\big)\ll V.
\end{equation}
In particular $0\le K(x,y)\ll1$ on all distinct pairs.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:meanheight}, a set of at least $9n/10$ labels has
$S^*(x)\ll V$. Map two such labels to $0,1$ in each coordinate.
The shifts of the levels leave all the integrated lengths unchanged.
For any two different labels $x,y$ in this set, by \eqref{eq:local}
and \eqref{eq:add} we have
\[
 \ang{\sum_j|d_j(x,y)-M_j|}\le L^*(x,y)+S^*(x)+S^*(y)\ll V .
\]
The normalizing pair has $i_j=0$, so~\eqref{eq:grid} gives
$\ang{\sum_j|M_j|}\ll V$. Pairs with the origin now give the desired
coordinate heights throughout the set, by~\eqref{eq:pf}.

By~\eqref{eq:delete} each remaining pin has three targets in this set
on one shell. The targets in split coordinates lie on the hyperbola
$(Z-Z_x)(W-W_x)=T_e\ne0$ and are noncollinear, since a line meets this
hyperbola in at most two points. Subtracting the three equations in pairs
gives two independent linear equations for $Z_x,W_x$. Solving them
uses a bounded number of field operations, so~\eqref{eq:pf} gives the
same height bound for $x$.

Finally, at any level $s<M_j$ where $x$ lies outside the giant,
more than half the other labels have $d_j(x,y)<s$.
Thus $S_j(x)\le 2\E_{y\ne x}(M_j-d_j(x,y))_+$.
By~\eqref{eq:grid} and the coordinate height bounds, integration gives
$S^*(x)\ll V$ for every $x$. The last assertion follows from~\eqref{eq:kernel}.
\end{proof}

\subsection{How much mass can very small cells carry?}
In the two lists the depths on one leg sum to $h_e$ up to grid errors.
As in \cite[\S4]{weak}, for a level $s$ in one list we consider the
complementary level in the other. Write $\op=3-j$ when the first
coordinate under consideration is $j$. For a fixed shell $e$ put
\[
                   s'=h_e-s+2\inftyind,\qquad x=x_e .
\]
For almost every $s$, we have
\begin{equation}\label{eq:exclude}
             F_e\cap C_j(x,s)\cap C_{\op}(x,s')=\varnothing .
\end{equation}
At infinity this follows from $\Delta_1+\Delta_2\le\log 2<2$.
At a finite place simultaneous membership requires equality in both
depth inequalities, leaving finitely many possible levels.

If neither $C_j(x,s)$ nor $C_{\op}(x,s')$ is a giant, then the
level $s$ lies in
\begin{equation}\label{eq:interval}
       [m_j(x),\,h_e+2\inftyind-m_{\op}(x)].
\end{equation}
The length of this interval, interpreted as zero when empty,
has integral $O(V)$ uniformly in $e$.
Indeed by~\eqref{eq:local} and~\eqref{eq:he}, for any fixed $y\in F_e$,
\[
 h_e-\sum_j m_j(x)
     =\sum_j (L_j(x,y)-\Delta_j(x,y))-S(y).
\]
The integrated positive part is $O(V)$ by~\eqref{eq:grid} and
Lemma~\ref{lem:height}. This observation will also be used when
restricting the shells several times.

\begin{lemma}\label{lem:upper}
For $t\le l\le u$ we have
\begin{equation}\label{eq:upper}
             \nu(a\le e^{-l})
                \ll\left(\frac{10+u-l}{10+u}\right)^A .
\end{equation}
\end{lemma}
\begin{proof}
Put $\tau=e^{-l}\le g$. By~\eqref{eq:ext} and~\eqref{eq:shell} it
suffices to show that
\[
    \int_{a\le\tau}\E_\omega
        \ind_C(x_e)\sqrt{|F_e\cap C|/k_e}\,d\I\ll V .
\]
For giant complements the integral is at most
$\E_\omega S^*(x_e)\ll V$. For actual cells and a fixed $e$,
only the cell $C_j(x_e,s)$ can contribute.
When the opposite cell at $s'$ is not a giant, use~\eqref{eq:interval}.

It remains to treat a giant in the other coordinate.
Change variables from $s$ to $s'$ separately for each $e$.
Fix $s'$ and put $D=P\setminus G_{\op}(s')$.
In coordinate $j$ let $X$ run over the maximal actual cells of size
at most $\tau n$, across \emph{all} levels. They are disjoint by nesting.
Each contributing leg $(x_e,y)$ has both endpoints in the same $X$
and $y\in D$ by~\eqref{eq:exclude}. When $k'=|F_e\cap C_j(x_e,s)|\ge1$,
its contribution per surviving leg is
$1/[n(n-1)g\sqrt{k'}]$ by the definition of $\omega$.
A leg determines $e$ and hence $s$ at this $s'$. The whole contribution is at most
\[
     \frac{\sum_X |X|\,|X\cap D|}{n(n-1)g}
          \le\frac{\tau |D|}{(n-1)g}\le 2|D|/n .
\]
After integration and summation over $j$ this costs at most $2A_0\ll V$.
\end{proof}
\section{Comparing different lists of pins}\label{sec:comparison}
The bound~\eqref{eq:upper} controls how much of $\nu$ can occur on
very small cells. To use it we need a lower bound on the mass of cells
of size at most $gn$. We will show that if this mass tends to zero,
then the pins on different perpendicular bisectors satisfy affine
equations with nearly equal slopes in logarithmic height. We then
recover the directions of almost all legs from these slopes.

\subsection{A signed comparison on distinct pairs}
For $2/n\le\lambda\le1/2$ define the nonnegative function
\begin{equation}\label{eq:tailrow}
 e_\lambda(x)=\int_{a\le\lambda}
          \ind_C(x)\frac{(|C|-1)_+}{n-1}\,d\mu,\qquad
 \E_P e_\lambda=\nu(a\le\lambda).
\end{equation}
A subset $U$ will always be compared using the original occurrences of
$P$, with no change in the decision to complement a cell.
The comparison has two outputs. The first controls the change in the
proportion of labels in a large cell. For a small cell the useful
quantity is instead the fraction of distinct pairs that it retains.
The second output combines the two ranges in one estimate.
The following form of the off-diagonal comparison in \cite[\S5]{weak}
keeps track of the individual rows in~\eqref{eq:tailrow}.

\begin{lemma}\label{lem:signed}
Suppose $U\subset P$ has size $m\ge 8$, $m\lambda\ge1$, and write
$p=|C\cap U|/m$. Set
\[
     \eta(U,\lambda)=\nu(a\le\lambda)+\E_U e_\lambda+\frac1{m\lambda}.
\]
Then
\begin{align}
 &\int_{a>\lambda}(p-a)^2\,d\mu+\int_{a\le\lambda}\pi_U(C^2)\,d\mu
       \ll \eta(U,\lambda),\label{eq:sq}\\
 &\int|\pi_U(C^2)-\pi(C^2)|\,d\mu
       \ll\sqrt{\eta(U,\lambda)}.\label{eq:tv}
\end{align}
\end{lemma}
\begin{proof}
Let $R_U$ be the following law on distinct pairs. The first label
is uniform in $U$. With probability $m/n$ choose the second uniformly
among the remaining members of $U$, and otherwise uniformly outside $U$.
Its second marginal is uniform on $P$. By~\eqref{eq:kernel},
\begin{equation}\label{eq:signed}
     \int\big(\pi_U(C^2)-2R_U(C^2)+\pi(C^2)\big)\,d\mu=0 .
\end{equation}
Directly,
\[
 \pi_U(C^2)=p^2-\frac{p(1-p)}{m-1},\qquad
 R_U(C^2)=ap-\frac{m}{n}\frac{p(1-p)}{m-1}.
\]
On $|C|\ge2$, $a\le2(|C|-1)/(n-1)$, so
\[
 \int_{|C|\ge2}ap\,d\mu\ll1,\qquad
 \int_{2\le|C|\le n\lambda}ap\,d\mu\le2\E_U e_\lambda .
\]
The first estimate follows by averaging the row bound in
Lemma~\ref{lem:height}. Also $\int_{|C|\ge2}a^2\,d\mu\le2$.
On $a>\lambda$ the difference between the integrand of~\eqref{eq:signed}
and $(p-a)^2$ is $O(p/m+a/n)$, costing $O(1/(m\lambda))$ after integration.
On the remaining cells the negative term has integral in absolute value
at most $4\E_U e_\lambda$, since singleton and empty cells give zero.
This proves~\eqref{eq:sq}.

On $a>\lambda$ the integral of $(p+a)^2$ is bounded, by~\eqref{eq:sq}
and $\eta(U,\lambda)\ll1$. Apply Cauchy--Schwarz to $|p-a|(p+a)$
and use the same diagonal correction. On $a\le\lambda$ bound the
integral in~\eqref{eq:tv} by the sum of the two pair masses.
\end{proof}

\subsection{Slopes on large subsets}
At each place we use a statistic of the actual partitions that shifts
exactly under an affine map. Let $\phi:[0,1]\to[0,1]$ be zero on
$[0,1/4]$, one on $[3/4,1]$, and linear between them. For $|U|\ge8$ put
\[
 T_{v,j}(U)=\E_{\rm grids}\int_\R
 \left[\phi\left(\max_{C\ {\rm actual}}\frac{|U\cap C|}{|U|}\right)
         -\ind_{\{s\le0\}}\right]ds ,
\]
where the maximum refers to coordinate $j$ at level $s$.
The integral is finite by~\eqref{eq:grid}, since the maximum equals one
below all distinct-pair depths and $1/|U|$ above them.

\begin{lemma}\label{lem:slope}
Let $U,U'\subset P$ satisfy the hypotheses of Lemma~\ref{lem:signed}
at a common $\lambda\le1/8$ with
$\max\{\eta(U,\lambda),\eta(U',\lambda)\}\le\eta$.
Suppose $Z_x=bW_x+c$ on $U$ and $Z_x=b'W_x+c'$ on $U'$, with
$b,b'\ne 0$. Then $h(b/b')\ll V\sqrt\eta$.
\end{lemma}
\begin{proof}
We first bound
\begin{equation}\label{eq:stat}
      \sum_v\sigma_v |T_{v,j}(U)-T_{v,j}(P)|\ll V\sqrt\eta.
\end{equation}
At any level where the values of $\phi$ differ, choose an actual
cell attaining the larger maximum. Pass to its complement if it is
the giant. For the resulting occurrence,
$\max(a,p)\ge1/4$ and the absolute difference of the two values is
at most $2|p-a|$. Indeed the smaller maximum is less than $3/4$,
so if we complemented the cell, at least one complement proportion
is greater than $1/4$.

The occurrences with $\max(a,p)\ge1/4$ have bounded $\mu$-measure,
since either $a\ge 1/4$ or $\pi_U(C^2)\ge p^2/2\ge1/32$.
The integral of $(p-a)^2$ there is $O(\eta)$ by~\eqref{eq:sq}.
For $a\le\lambda$ this uses $p\ge1/4$ and
$(p-a)^2\le p^2\le2\pi_U(C^2)$. Now Cauchy--Schwarz proves~\eqref{eq:stat}.

The maximum in $T_{v,j}(U)$ uses only the coordinate list on $U$.
By covariance in Construction~\ref{con:grid},
$T_{v,1}(U)=T_{v,2}(U)-\log|b|_v$. The corresponding equation holds on $U'$.
Subtract them and use~\eqref{eq:stat} for both sets and both coordinates.
The result follows from~\eqref{eq:pf}.
\end{proof}

\subsection{Recovering the directions from bases}
For distinct labels put $\theta_{xy}=(Z_y-Z_x)/(W_y-W_x)$.
If $y,z$ are targets of a shell at $x$, subtraction in~\eqref{eq:product}
shows that all the pins $x$ of this base satisfy
\begin{equation}\label{eq:base}
       Z_x=b_{yz} W_x+c_{yz},\qquad
       b_{yz}=-\theta_{yz}
         =\frac{(Z_y-Z_x)(Z_z-Z_x)}{T_e},
\end{equation}
where $c_{yz}=(Z_yW_y-Z_zW_z)/(W_y-W_z)$.
For three distinct targets $y,z,w$ on the same shell we thus have
\begin{equation}\label{eq:three}
                        \theta_{xy}=b_{yz}b_{yw}/b_{zw}.
\end{equation}

\begin{lemma}\label{lem:mass}
There is an absolute constant $b_*>0$ with $\nu(a\le e^{-t})\ge b_*$
along the sequence for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Suppose on a subsequence that $\nu(a\le e^{-t})=o(1)$.
Set $\lambda=e^{-t}$ and remove the labels with
$e_\lambda(x)>\sqrt{\nu(a\le\lambda)}$. There remain $n-o(n)$ labels.
For every subset of these labels of size at least $e^{5t/4}$ we have
$\eta(U,\lambda)=o(1)$ uniformly. Call a base frequent here if it has
at least $e^{5t/4}$ different pins among the remaining labels.
By Lemma~\ref{lem:slope} and~\eqref{eq:base}, the ratios of the slopes
of any two frequent bases have height $o(V)$.

\guide{From a base to a leg.}
One base gives the slope in~\eqref{eq:base}. To recover the direction
of a leg by~\eqref{eq:three}, we need three bases on the same shell.
This is why we sample three targets.

Choose $e$ by a uniform leg and take three independent targets
$y,z,w$ on this shell. With probability $1-o(1)$ the pin was retained
and the three targets are distinct. Indeed
$\Pr(k_e<e^{3t/2})\le g e^{3t/4}=e^{-t/4}$.
For $k_e\ge e^{3t/2}$ a prescribed triple $(x_e,y,z)$ has probability
at most $e^{-3t/2}/[n(n-1)]$. Summing over bases and their retained
pins, the probability of a distinct but infrequent base with retained
pin and such a shell is at most $e^{-t/4}$.
All three bases are therefore frequent with probability $1-o(1)$.
Fix the slope $b_0$ of any frequent base. By~\eqref{eq:three}
there is a symmetric set of $n(n-1)-o(n^2)$ legs such that uniformly
\begin{equation}\label{eq:gooddirection}
                           h(\theta_{xy}/b_0)=o(V).
\end{equation}
We obtain a contradiction in each of the two possible cases after
passing to a further subsequence.

\noindent\textbf{Case 1. $V\to\infty$.}
Choose a leg in~\eqref{eq:gooddirection} whose two endpoints each have
$n-o(n)$ neighbors there. Map its endpoints to $0,1$ in both lists.
The new directions are the old ones divided by the direction of this
leg. The new coordinate heights are still $O(V)$ by~\eqref{eq:height}.
For a common neighbor with normalized coordinates $(Z,W)$, put
$b=Z/W$ and $b'=(Z-1)/(W-1)$. We have $h(b)+h(b')=o(V)$.
Unless $Z=W$, we obtain
\[
             W=\frac{1-b'}{b-b'},\qquad Z=bW,
             \qquad h(Z)+h(W)=o(V).
\]
The line $Z=W$ contains at most $1+2\max_xD_x(P)=o(n)$ labels,
since every shell at the normalized origin meets it in at most two.
Thus the mean coordinate height is $o(V)$.
By~\eqref{eq:pf} and~\eqref{eq:grid}, in these coordinates
\[
                      \ang{\E_\pi \sum_j |d_j(x,y)|}=o(V).
\]

On the other hand, at a level $s>0$ the sum of the transformed pair
masses is at most the probability of sharing an actual cell at that
level. At $s<0$ it is at most twice the probability of separation.
Indeed, with no giant this last probability is at least $1/2$.
With a giant of proportion $a_0>1/2$, the transformed sum is at most
$2(1-a_0)^2$ and the probability of separation is at least
$2a_0(1-a_0)$. Integrating over the two half-lines gives
$V\le2\ang{\E_\pi\sum_j|d_j(x,y)|}$. This contradicts the invariance of
$V$ under the two changes of coordinates.

\noindent\textbf{Case 2. $V$ stays bounded.}
On each shell keep the targets satisfying~\eqref{eq:gooddirection}
as one part if nonempty, and put each other target in a singleton.
The total number of parts is $o(n^2)$ by~\eqref{eq:delete}.
For $y,z$ in the same part at $x$, the ratio
$w=(Z_y-Z_x)/(Z_z-Z_x)$ satisfies $w^2=\theta_{xy}/\theta_{xz}$,
so $h(w)=o(1)$ uniformly.

Write $\E_\infty$ for the weighted mean over infinite places, and put
$v_{xy}=(Z_y-Z_x)/|Z_y-Z_x|$ in the chosen embedding.
For $0<s<1$, $w\ne 0,1$ and $\zeta=w/|w|$, we have
\begin{equation}\label{eq:angular}
  -\log|1-s\zeta|
    \le -\log|1-w|+\llog|w|-\tfrac12\log s
             +\frac{\big|\log|w|\big|}{1-s}.
\end{equation}
Indeed $|1-w|/\max(1,|w|)\le |1-\zeta|+\big|\log|w|\big|$ and
$|1-\zeta|\le s^{-1/2}|1-s\zeta|$.
Divide by $s^{-1/2}|1-s\zeta|\ge1-s$ and use $\log(1+a)\le a$
for $a\ge0$. By the product formula applied to $1-w$ and the finite-place
triangle inequality, $\E_\infty[-\log|1-w|]\le h(w)$.

For a part $B$ of size $k$ use the absolutely convergent expansion
$-\log|1-s\zeta|=\sum_{l\ge1}s^l\operatorname{Re}(\zeta^l)/l$.
For $\zeta=v_{xy}/v_{xz}$, averaging each frequency over $y,z\in B$
gives the square of the modulus of a mean.
Retain $l=1$, use~\eqref{eq:angular} off the diagonal, and bound the
diagonal separately. We obtain
\[
    s\,\E_\infty\left|\frac1k\sum_{y\in B}v_{xy}\right|^2
         \le o_s(1)-\tfrac12\log s-\frac{\log(1-s)}{k}.
\]
Here $o_s(1)$ tends to zero for each fixed $s$.
Multiply by $k$, sum over the parts and use Cauchy--Schwarz at each pin.
Since there are $o(n^2)$ parts, first letting $n\to\infty$ and then
$s\uparrow1$ gives
\[
             \E_\infty\sum_x\left|\sum_{y\ne x}v_{xy}\right|^2=o(n^3).
\]
In every embedding, expansion over unordered triangles gives a lower
bound $n(n-1)+2\binom n3$ for this sum.
Indeed the three interior angle cosines sum to at least one
(by $\cos A+\cos B+\cos C=1+4\sin(A/2)\sin(B/2)\sin(C/2)$),
also in the collinear case. This contradiction completes the proof.
\end{proof}
\section{A quantile of the cell sizes}\label{sec:quantile}
We now choose the scales for the iteration. A fixed positive portion of the
overlap will have to occur on cells small enough to decrease the size
substantially. At the same time we will need much more accurate comparisons
on the sets used to estimate exceptional pairs.

\subsection{Choice of parameters}
Think of $-\log a$ as the decrease in log size when passing from $P$
to a cell. We choose $r$ so that a fixed amount of pair mass sees a
decrease of at least $r$. The two inequalities below differ at equality
because the cell sizes are discrete.
Fix a sufficiently small absolute $c_0\in(0,\min\{1/16,b_*/4\})$.
The remaining smallness conditions, in Section~\ref{sec:shell}, depend
only on $b_*$ and the constants in Lemmas~\ref{lem:height},
\ref{lem:signed} and~\ref{lem:slope}.
Choose $r$ so that
\begin{equation}\label{eq:quantile}
     \nu(a\le e^{-r})\ge c_0,\qquad \nu(a<e^{-r})\le c_0 .
\end{equation}
Take the largest possible $r$ in the first inequality. The measure
$\nu$ is supported on finitely many sizes, all at least two.
By Lemma~\ref{lem:mass}, $r\ge t$. By~\eqref{eq:upper},
\[
 c_0\ll (1-r/(10+u))^A\le e^{-Ar/(10+u)}.
\]
Consequently
\begin{equation}\label{eq:scales}
 \rho=\frac ru\ll_{c_0} A^{-1}=o(1),\qquad
           r\ge t\ge A\log(10+u).
\end{equation}

In the remaining sections $\er$ denotes any quantity of absolute value
$o(\rho^B)$ for every fixed $B>0$, uniformly over the specified choices.
It can differ at each occurrence. Finite sums and fixed positive powers
of absolute errors of this kind are again of this kind, as is the product
with a fixed power of $\rho^{-1}$. Put
\begin{equation}\label{eq:q}
 w=\sqrt A\log(1/\rho),\qquad q=e^{-w},\qquad
 p_0=q^{1/16},\qquad M=n e^{-100r}.
\end{equation}
Then $w\to\infty$, $w\le\sqrt A\log(10+u)=o(t)$ and $M=n^{1-o(1)}$.
For any fixed positive $c,B,C$ we have
\begin{equation}\label{eq:error}
 q^c=\er,\qquad q^{-B}\big((C\rho)^{cA}+e^{-cr}\big)=\er.
\end{equation}
For example the logarithm of $q^{-B}(C\rho)^{cA}$ is
$-(cA-B\sqrt A)\log(1/\rho)+cA\log C$.

The thresholds $e^{-r}$ and $q$ have different functions.
The first sets the scale of a useful decrease. The larger cutoff
$q$ specifies which cells can be used at any step, even when that
step gives a smaller decrease.

\begin{definition}\label{def:fine}
Write $\F$ for the family of occurrences of actual cells with
$2\le|C|\le qn$, called fine cells, and put
\[
 \beta=\nu(\F),\qquad
 K_{\fine}(y,z)=\int_{\F}\ind_C(y)\ind_C(z)\,d\mu
                         \quad(y\ne z).
\]
Write $\alpha=\nu(a>q)$ and $K_{\rm c}$ for the corresponding integral
over $a>q$, including transformed complements.
\end{definition}

For $b\le1/2$ the $\nu$-mass of giant complements with $a\le b$ is
at most $bA_0/V\ll b$, since $\pi(C^2)\le a^2$.
Thus $\alpha+\beta=1+O(q)$ and
\begin{equation}\label{eq:beta}
                      \beta\ge b_*/2
\end{equation}
by $q\ge e^{-t}$ and Lemma~\ref{lem:mass}. Also $\mu(\F)<\infty$ for
each $P$, since $\pi(C^2)\ge2/[n(n-1)]$ on $\F$.

\subsection{Three applications of the signed comparison}
We will use the same labels for all three comparisons. The
determinant argument needs high accuracy on large samples. Lists of
pins on a bisector can be much shorter, but there we can tolerate a
fixed error. The stopping argument also needs an intermediate estimate
to ensure that the intersections shrink.
We construct a set $Q\subset P'$ of at least $n/2$ labels.
For each of the following cutoffs $\lambda$, discard labels with
$e_\lambda(x)>\sqrt{\nu(a\le\lambda)}$.
By~\eqref{eq:tailrow}, the proportion lost is at most this square root.
All comparisons below use $U\subset Q$ of size $m$ and $p=|U\cap C|/m$.
They continue to hold after further removals from $Q$.

\paragraph{High accuracy for $m\ge M$.}
Take $\hc=e^{-u+300r}$. Since $u-300r\ge t$ eventually,
\eqref{eq:upper} gives $\nu(a\le\hc)\ll(301\rho)^A$.
As $M\hc=e^{200r}$, by Lemma~\ref{lem:signed},
\begin{equation}\label{eq:precise}
 \int_{a>\hc}(p-a)^2\,d\mu+\int_{a\le\hc}\pi_U(C^2)\,d\mu+
   \int|\pi_U(C^2)-\pi(C^2)|\,d\mu\le E_{\rm h}
\end{equation}
where $E_{\rm h}\ll(301\rho)^{A/4}+e^{-100r}$.
In particular $q^{-B}E_{\rm h}=\er$ for every fixed $B>0$.

\paragraph{Fixed accuracy for $m\ge e^{3r}$.}
Take $\rc=e^{-r}/2$. By the strict inequality in~\eqref{eq:quantile},
the tail has mass at most $c_0$, even if the size $ne^{-r}$ is an atom.
The loss in labels is at most $\sqrt{c_0}n$ and
\begin{equation}\label{eq:rough}
       \eta(U,\rc)\le c_0+\sqrt{c_0}+2e^{-2r}\ll\sqrt{c_0}.
\end{equation}

\paragraph{Convergence for $m\ge n^{1/2}$.}
Take $\scut=n^{-1/4}$. By~\eqref{eq:scales} we can use~\eqref{eq:upper}
at $l=u/4$, giving $\nu(a\le\scut)=o(1)$.
Hence
\begin{equation}\label{eq:medium}
                      \eta(U,\scut)=o(1).
\end{equation}
All these choices meet the size conditions of Lemma~\ref{lem:signed}
for large $n$. We still have at least $(1-\sqrt{c_0}-o(1))n$ labels.

\subsection{A one-sided bound on smaller subsets}
The error $o(1)$ in~\eqref{eq:medium} could accumulate if used
at every step of the iteration. We need the much smaller error $\er$
for an upper bound only. For this we first control two functions
label by label using~\eqref{eq:precise}.

\begin{lemma}\label{lem:one}
After discarding $O(M)$ further labels we have for every $y\in Q$
\begin{equation}\label{eq:cal}
       \delta_y=\er,\qquad
       b_y:=\int_{a>q}\ind_C(y)a\,d\mu=\alpha+\er .
\end{equation}
For every $U\subset Q$ with $m\ge n^{1/2}$ we have
\begin{equation}\label{eq:one}
             \int_\F\pi_U(C^2)\,d\mu\le\beta+\er .
\end{equation}
\end{lemma}
\begin{proof}
On every set of $m\ge M$ remaining labels, the mean of $\delta_y$
is $O(E_{\rm h})$ by~\eqref{eq:kernel} and~\eqref{eq:precise}.
The mean of $b_y$ differs from $\int_{a>q}a^2\,d\mu$
by $O(\sqrt{E_{\rm h}})$ by Cauchy--Schwarz, since $q>\hc$ and
$\int_{a>q}a^2\,d\mu\le2$.
Also
\[
     0\le\int_{a>q}a^2\,d\mu-\alpha
        =\int_{a>q}\frac{a(1-a)}{n-1}\,d\mu\ll\frac1{nq}.
\]
For each function discard the largest and the smallest $\lceil M\rceil$
values. Every remaining value lies between the two corresponding means,
proving~\eqref{eq:cal}.

For $m\ge n^{1/2}$, nonnegativity of the integrated square on $a>q$
now gives
\[
    \int_{a>q}p^2\,d\mu
       \ge 2\E_U b_y-\int_{a>q}a^2\,d\mu=\alpha+\er.
\]
Replacing $p^2$ by $\pi_U(C^2)$ costs $O(1/(mq))=\er$
by the row bound $\int_{|C|\ge2}ap\,d\mu\ll1$.
The full pair mean is $1+2\E_U\delta_y=1+\er$.
Subtract the lower bound on $a>q$ and use $\alpha+\beta=1+O(q)$.
\end{proof}
\section{Simultaneous proximity in the two coordinates}\label{sec:det}

The kernel $K_{\fine}$ adds contributions from the two coordinates.
Here we need a different test. At a fixed place, raise the level in
each coordinate by the same amount above its last giant level.
A pair contributes only while it remains together in both partitions.
The determinant bounds a weighted integral of these lengths.
Fix a place and the grids of Construction~\ref{con:grid}. For~$s>0$ let~$\mathcal B(s)$
be the partition of~$P$ into the nonempty intersections~$B=C_1\cap C_2$ of actual cells
in the two coordinates at levels~$M_1+s$ and~$M_2+s$, respectively. We keep the place,
grids, level and both parents as part of the occurrence of~$B$. Define
\begin{equation*}
 \int f(B)\,d\chi
 =\frac1V\ang{\int_0^\infty
       \sum_{B\in\mathcal B(s)} f(B)\,ds}\,.
\end{equation*}
A star on the integral restricts it to occurrences with~$\max(|C_1|,|C_2|)\le p_0 n$. For distinct labels define
\begin{equation}\label{eq:joint-kernel}
 J(y,z)=\int_*\ind_B(y)\ind_B(z)\,d\chi\,.
\end{equation}

\begin{proposition}\label{prop:joint}
Outside a set of~$O(n^2e^{-25r})$ ordered pairs of distinct labels in~$Q$, we have uniformly
\begin{equation*}
                        J(y,z)=\er\,.
\end{equation*}
\end{proposition}

We first bound the integral over joint cells with an extra weight that increases as the
proportion of a sample in the cell decreases. This weight will allow us to count
exceptional pairs even when many of them lie in the same small subset.

\subsection{An evaluation determinant}

Put~$d=\lfloor n^{\kappa/2}/4\rfloor$ and~$D=\binom{d+2}{2}$, so that~$D\asymp n^\kappa$
and~$D\le n^\kappa/8$ for large~$n$. For a set~$T\subseteq Q$ of~$D$ labels consider the
determinant
\begin{equation*}
        \Delta_T=\det\bigl[Z_1(x)^a Z_2(x)^b\bigr]_{x\in T,\ a+b\le d}
\end{equation*}
with one column for each monomial of total degree at most~$d$. Write~$b(k)$ for the sum
of the~$k$ smallest degrees in this list, counting multiplicities. Then~$b(0)=b(1)=0$
and~$b(k)\gg k^{3/2}$ for~$2\le k\le D$. Indeed, the~$i$th degree~$l_i$ in increasing
order satisfies~$i\le(l_i+1)^2$, so~$l_i\ge\sqrt i/2$ for~$i\ge2$.

\begin{lemma}\label{lem:joint-det}
Every~$T$ with~$\Delta_T\ne0$ satisfies
\begin{equation*}
             \int b(|T\cap B|)\,d\chi\ll dD
\end{equation*}
with an absolute implied constant.
\end{lemma}

\begin{proof}
We first record the order of vanishing forced by each cluster of
rows. The key point is that the bounds for nested clusters hold
for the same monomial. We can therefore add them with weights given
by the lengths of the levels on which the clusters persist.

\guide{The tree of rows.} At a fixed place~$v$ and fixed grids, restrict the
partitions~$\mathcal B(s)$ to~$T$. They form a finite forest whose roots are the parts
at~$s=0+$ and whose leaves are singletons. Each part that persists unchanged gives one
node. Write~$t_C$ for the depth~$s$ at which a nonsingleton node~$C$ splits. Injectivity
makes every such depth finite. We disregard endpoints of the intervals of constancy.

Choose a representative label in each node. Introduce a pair of indeterminates for the
coordinates of each root representative and a pair for each edge, representing the
change in coordinates from the parent representative to the child representative. In
row~$x$ of the determinant substitute the root coordinates plus the increments along the
path to~$x$. The resulting polynomial~$F$ has integer coefficients and specializes
to~$\Delta_T$.

\guide{Vanishing at one node.} For one node~$C$, multiply all increments below~$C$,
including those on the edges leaving~$C$, by a variable~$\tau$. In each row~$x\in C$ the
argument of the monomials becomes~$c+\tau u_x$ with the same center~$c$. The binomial
theorem writes that row as
\begin{equation*}
             \sum_{|\alpha|\le d}\tau^{|\alpha|}u_x^\alpha R_\alpha(c)
             \qquad(\alpha\in\Z_{\ge0}^2)\,,
\end{equation*}
where the row vector~$R_\alpha(c)$ is independent of~$x$. Repeating an index~$\alpha$ in
two rows of~$C$ gives zero in the multilinear expansion. Thus~$\tau^{b(|C|)}$ divides
the scaled determinant.

The variables before scaling are independent, so each monomial with nonzero coefficient
in~$F$ has degree at least~$b(|C|)$ in the increments below~$C$. This holds
simultaneously for all nodes.

\guide{Summing over depths.} Give the two increments on edge~$e$ the weight~$t_e$ equal
to the splitting depth of its parent. For any surviving monomial let~$a_e$ denote its
total degree in these two variables. Then
\begin{equation}\label{eq:joint-order}
       \sum_e t_e a_e \ge I_v(T),
       \qquad I_v(T)=\int_0^\infty
       \sum_{B\in\mathcal B(s)}b(|T\cap B|)\,ds\,.
\end{equation}
Indeed, at depth~$s$ the edges with~$t_e>s$ are precisely the disjoint families of edges
below the current parts. Sum the degree bounds over those parts and integrate in~$s$.

\guide{Local bounds on the determinant.} For each label~$x$ put
\begin{equation*}
 H_v(x)=\max\{1,|Z_1(x)|_v,|Z_2(x)|_v,e^{-M_1},e^{-M_2}\}\,.
\end{equation*}
At a finite place the root coordinates on the path to~$x$ have modulus at most~$H_v(x)$.
Each increment on that path has modulus at most~$H_v(x)e^{-t_e}$, since the two
representatives share both cells up to their parent's splitting depth. At infinity the
bounds hold with additional factors~$1+\sqrt2$ and~$\sqrt2$, respectively, by the
diameter of a square.

At a finite place the ultrametric inequality and~\eqref{eq:joint-order} give
\begin{equation*}
          \log|\Delta_T|_v\le d\sum_{x\in T}\log H_v(x)-I_v(T)\,.
\end{equation*}
In fact, every surviving monomial comes from at least one term in the original
determinant expansion. That term assigns each factor to a row on whose path it lies,
with at most~$d$ factors per row. The collected integer coefficient has modulus at most
one.

At infinity enlarge each increment modulus by~$e^{t_e/2}$. Along the path to~$x$, the
sum of the enlarged moduli in either coordinate, including the unchanged root modulus,
is at most~$C H_v(x)$ for an absolute~$C$. Indeed the depths on a path increase strictly
and lie in the union of two translates of~$(\log 2)\Z$, one for each dyadic grid.
Thus~$\sum_e e^{-t_e/2}$ along the path is bounded by two geometric series.

By~\eqref{eq:joint-order} the original modulus is at most~$e^{-I_v(T)/2}$ times the
polynomial with absolute coefficients evaluated at the enlarged moduli.

Here we first collect like terms in~$F$ so that the degree bounds apply. We may then
bound this last polynomial by taking absolute values throughout the original expansion,
giving at most~$D!\prod_{x\in T}(C H_v(x))^d$. Since~$\log D!\ll dD$, we obtain
\begin{equation*}
       \log|\Delta_T|_v\le d\sum_{x\in T}\log H_v(x)+O(dD)-I_v(T)/2\,.
\end{equation*}

\guide{Averaging over places.} The determinant is independent of the grids. Average the
local bounds and use the product formula~\eqref{eq:pf} for~$\Delta_T\ne0$. The weights
at infinity sum to one, and by~\eqref{eq:height},
\begin{equation*}
  \big\langle\log H_v(x)\big\rangle
  \le \sum_{j=1}^2 h(Z_j(x))+\ang{\sum_{j=1}^2|M_j|}
  \ll V\,.
\end{equation*}
As~$V\gg1$, this gives~$\langle I_v(T)\rangle/V\ll dD$, as required.
\end{proof}

\subsection{Sampling with a prescribed pair}

For~$U\subseteq Q$ of size~$m\ge M$ write~$p=p_U(B)=|U\cap B|/m$. Recall
that~$\pi_U(B^2)=|U\cap B|(|U\cap B|-1)/(m(m-1))$ excludes the diagonal.

\begin{lemma}\label{lem:joint-weight}
Uniformly in these sets~$U$,
\begin{equation}\label{eq:joint-weight}
           \int \frac{\pi_U(B^2)}{\sqrt{p+D^{-1}}}\,d\chi\ll1\,.
\end{equation}
\end{lemma}

\begin{proof}
\guide{Keeping the determinant nonzero.} Choose a uniform~$D$-element subset~$T$ of~$U$
independently of the grids and let~$G$ be the event~$\Delta_T\ne0$. Given that~$T$
contains two prescribed distinct labels~$y,z$, expose these labels first. Their rows are
independent by the columns~$1,Z_1$.

As long as fewer than~$D$ rows have been exposed, some nonzero polynomial in~$K_0[X,Y]$
of degree at most~$d$ vanishes on the exposed labels. Any further row in their span must
also annihilate its coefficient vector.

By~\eqref{eq:unisolvent} there are at most~$n^{1-2\kappa}$ such labels.

Since~$m\ge M\ge n^{1-\kappa}$ eventually, the union bound gives
\begin{equation*}
         \PP(G\mid y,z\in T)\ge 1-\frac{Dn^{1-2\kappa}}{m-D+1}
                  \ge \frac12\,.
\end{equation*}

\guide{Counting rows in a joint cell.} Fix~$B$ and put~$k=|T\cap B|$. For~$y,z\in U\cap B$ distinct,
\begin{equation*}
        \E(k\mid y,z\in T)
          =2+(D-2)\frac{|U\cap B|-2}{m-2}\le 2+Dp\,.
\end{equation*}
Conditioning further on~$G$ increases this upper bound by at most a factor of two.
Jensen's inequality for~$s^{-1/2}$ under the latter conditioning therefore yields
\begin{equation*}
        \E(\ind_G k^{-1/2}\mid y,z\in T)\gg (1+Dp)^{-1/2}\,.
\end{equation*}
Sum over ordered distinct pairs in~$U\cap B$, each included in~$T$ with
probability~$D(D-1)/(m(m-1))$. Since~$b(k)\gg k(k-1)/\sqrt k$ for~$k\ge2$, this gives
\begin{equation*}
          \E[\ind_G b(k)]\gg\frac{D^2\pi_U(B^2)}{\sqrt{1+Dp}}\,.
\end{equation*}
Both sides vanish for~$|U\cap B|<2$. Integrating and applying Lemma~\ref{lem:joint-det}
on~$G$ proves~\eqref{eq:joint-weight}, since~$dD\asymp D^{3/2}$.
\end{proof}

\subsection{Counting the exceptional pairs}

We apply the weighted estimate to the subset with the highest
normalized count of pairs on which $J$ is large.

\begin{proof}[Proof of Proposition~\ref{prop:joint}]
We first show that uniformly for~$m\ge M$,
\begin{equation}\label{eq:joint-small}
                    \int_*\pi_U(B^2)\,d\chi=\er\,.
\end{equation}
Write~$a_1=|C_1|/n$ and~$p_1=|U\cap C_1|/m$. Where~$p_1\le\sqrt{p_0}$, we
have~$p\le\sqrt{p_0}$, so~\eqref{eq:joint-weight} bounds this contribution
by~$O(p_0^{1/4}+D^{-1/2})=\er$. Elsewhere on the starred family,~$p_1>2a_1$ for
large~$n$. At any given level, the joint cells within a fixed~$C_1$ are disjoint, so
their pair probabilities sum to at most~$\pi_U(C_1^2)$. If~$a_1>\hc$, bound this
by~$p_1^2\le4(p_1-a_1)^2$. If~$a_1\le\hc$, keep~$\pi_U(C_1^2)$ itself. Above~$M_1$ the
actual cells occur unchanged in the transformed family, and the shift by~$M_1$ preserves
level measure. Both integrals are therefore~$\er$ by~\eqref{eq:precise}.

Since~$D^{-1}\ll n^{-\kappa}\le M/m$, Cauchy--Schwarz applied to~\eqref{eq:joint-weight} and~\eqref{eq:joint-small} gives
\begin{equation*}
   L_*=\sup_{\substack{U\subseteq Q\\m=|U|\ge M}}
           \int_*\pi_U(B^2)(p+M/m)^{-1/4}\,d\chi=\er\,.
\end{equation*}
\guide{Passing from an average to a count.} Take~$\eta=5L_*+e^{-r}=\er$. For
any~$U\subseteq Q$, let~$E(U)$ count its ordered distinct pairs with~$J(y,z)\ge\eta$.
Consider
\begin{equation*}
                L=\max_{\varnothing\ne U\subseteq Q}
                          \frac{E(U)}{|U|^{7/4}M^{1/4}}\,.
\end{equation*}
If~$L>1$, a maximizing set has size~$m>M$. For~$k=|U\cap B|=mp\ge2$, the two
bounds~$E(U\cap B)\le k(k-1)$ and~$E(U\cap B)\le Lk^{7/4}M^{1/4}$ give
\begin{align*}
 \frac{E(U\cap B)}{E(U)}
 &\le \pi_U(B^2)\min\{(m/M)^{1/4},2p^{-1/4}\}\\
 &\le 4\pi_U(B^2)(p+M/m)^{-1/4}\,.
\end{align*}
The last bound holds also for~$k<2$. Integrating and using~\eqref{eq:joint-kernel} gives
\begin{equation*}
             \eta E(U)\le\int_* E(U\cap B)\,d\chi
                          \le4L_*E(U)\,,
\end{equation*}
a contradiction. Hence~$L\le1$ and~$E(Q)\le n^{7/4}M^{1/4}=n^2 e^{-25r}$.
\end{proof}
\section{Pair estimates for fine cells}\label{sec:rows}
Proposition~\ref{prop:joint} deals with a pair that stays close in both
coordinates. A comparison of the two depths also has to allow for a label
leaving the giant very early, and for small changes in the levels. We
estimate these contributions separately. The precision of the estimates
and the number of exceptional pairs will play different roles.

\subsection{Lengths near the last giant level}
At a given place and choice of grids put $B(y)=\max_j S_j(y)$.
Choose a number $D_v\ge w\inftyind$, which may also depend on the grids,
so that
\begin{align}
     \#\{y:S_j(y)>D_v\}&\le p_0n\quad(j=1,2),\label{eq:width1}\\
     |C_j(y,M_j+s)|&\le p_0 n\qquad(s>D_v,\ y\in P,\ j=1,2),
            \label{eq:width2}\\
       V^{-1}\ang{D_v}&\ll w+p_0^{-2}.\label{eq:width3}
\end{align}
For example, add to $w\inftyind$ the lengths of the initial intervals
of positive $s$ on which either of the first two requirements fails
with threshold $s$, in either coordinate. The first lengths have
integral at most $A_0/p_0$. Above $M_j$ all cells are actual,
and a cell of mass greater than $p_0$ contributes at least
$p_0^2/2$ to the pair mass, since $np_0\to\infty$.
This bounds the integral of the other lengths by $2V/p_0^2$.

For distinct $y,z$ let $\ell_j(y,z)$ be the length of levels at
which they share an actual cell of size at most $qn$ in coordinate $j$.
Define
\begin{align}
 J_{\tail}(y,z)
   &=\frac1V\ang{\min\{(B(y)-D_v)_+,(B(z)-D_v)_+\}},\label{eq:tail}\\
 J_{\shortc}(y,z)
   &=\frac1V\ang{\sum_j\min\{\ell_j(y,z),100D_v\}}.\label{eq:short}
\end{align}
The second integral bounds the contribution from any selection
of at most $100D_v$ units of the common fine levels at each place,
grid and coordinate.

\begin{proposition}\label{prop:pairs}
There is a symmetric set $\mathcal X$ of $O(n^2e^{-25r})$ ordered
distinct pairs in $Q$ such that off $\mathcal X$, uniformly,
\begin{equation}\label{eq:good}
       K_{\fine}(y,z)=\beta+\er,\qquad
       J_{\tail}(y,z)+J_{\shortc}(y,z)+J(y,z)=\er .
\end{equation}
\end{proposition}
\begin{proof}
We estimate the mean of a row on every $U\subset Q\setminus\{y\}$
of size $m\ge M$. If this mean differs from a fixed number by at most
$\epsilon$ for every such $U$, fewer than $M$ entries can exceed that
number by more than $\epsilon$. The analogous lower bound has the
same exception count. We apply this observation with uniform errors $\er$.

First, $\int_{a>q}\ind_C(y)\,d\mu\ll q^{-1}$ by the row bound in
Lemma~\ref{lem:height}. By~\eqref{eq:precise} and Cauchy--Schwarz,
\[
      \left|\E_{z\in U}K_{\rm c}(y,z)-b_y\right|
           \ll q^{-1/2}\sqrt{E_{\rm h}}=\er .
\]
By~\eqref{eq:cal} this controls $K_{\rm c}$ with reference value $\alpha$.

For the remaining estimates, let $\mathcal A$ be any subfamily of the
transformed occurrences of size at most $bn$ with
$\sup_y\int_{\mathcal A}\ind_C(y)\,d\mu\le H$. We may include singletons
when this diagonal bound holds. The ambient pair mass is at most $bH$
because $\pi(C^2)\le a^2\le ba$. Thus for $p=|U\cap C|/m$,
\begin{equation}\label{eq:diag}
     \int_{\mathcal A}p^2\,d\mu
        \le bH+E_{\rm h}+2H/m.
\end{equation}
Here we used~\eqref{eq:precise} for the pair mass and integrated
$p(1-p)/(m-1)$ for the diagonal. The mean in a fixed row of the kernel
on this family is at most the square root of $H$ times the square root
of the right hand side.

For giant complements of proportion at most $q$ we have $H\ll1$ by
\eqref{eq:height}. Thus their row means are $\er$.
Subtracting their kernel and $K_{\rm c}$ from~\eqref{eq:kernel}
gives the assertion on $K_{\fine}$ outside $O(nM)$ pairs.

For $J_{\tail}$ use the sets $\{y:B(y)>s\}$ for $s>D_v$, with level
measure $ds$ and normalized integral $V^{-1}\ang{\cdot}$.
These sets are unions of two giant complements of proportion
at most $p_0$ at levels $M_j-s$, up to endpoints.
Their diagonal bound is $O(1)$ by~\eqref{eq:height}.
The squared proportion of the union is at most twice the sum of
the two squared proportions. Hence~\eqref{eq:diag} for the corresponding
complements gives an integrated square $O(p_0+E_{\rm h}+1/M)$.
Cauchy--Schwarz bounds the row mean by $\er$.

For $J_{\shortc}$, in each coordinate retain only the first $100D_v$
units of levels along the path of each label on which its cell has
size at most $qn$. This selects whole cells because all members of a
cell have the same ancestors. The common levels selected for two
different labels have length exactly $\min\{\ell_j(y,z),100D_v\}$.
Here $H\ll w+p_0^{-2}\ll q^{-1/8}$ by~\eqref{eq:width3}.
Using $b=q$ in~\eqref{eq:diag} gives a row mean bounded by
\[
 O\big((qH^2+HE_{\rm h}+H^2/M)^{1/2}\big)=\er
\]
by~\eqref{eq:error}. These row arguments add $O(nM)$ exceptional
pairs in total. Include the exceptional set from
Proposition~\ref{prop:joint} and the reversals of all pairs.
\end{proof}

\subsection{How the pin separates two targets}
A typical surviving leg lies in fine cells of total measure close
to $\beta$. Two such legs need not lie in the same cells. We measure
the discrepancy by the symmetric difference of the two families of
occurrences.
For a fixed pin $x$ define the pseudometric
\begin{equation}\label{eq:dist}
 \dist_x(y,z)=\int_\F\ind_C(x)|\ind_C(y)-\ind_C(z)|\,d\mu
                    \qquad (y,z\ne x).
\end{equation}
The triangle inequality holds pointwise in the integrand.
We call a distinct pair in $Q$ exceptional if it belongs to $\mathcal X$.

\begin{lemma}\label{lem:dist}
If $y,z$ are different targets of one shell at $x$ and both legs
are nonexceptional in $Q$, then
\begin{equation}\label{eq:dist-height}
 \dist_x(y,z)\le \frac4V h\left(\frac{Z_y-Z_x}{Z_z-Z_x}\right)+\er .
\end{equation}
\end{lemma}
\begin{proof}
At a fixed place and grid in coordinate $j$, the length in~\eqref{eq:dist}
is at most $|d_j(x,y)-d_j(x,z)|$ by nesting.
It is also at most the common fine length of the leg with larger
sharing depth. The excess over $|i_j(x,y)-i_j(x,z)|$ is thus at most
\[
 \min\{\ell_j(x,y),100D_v\}+\min\{\ell_j(x,z),100D_v\}
       +\sum_{a\in\{y,z\}}|\Delta_j(x,a)|\ind_{\{|\Delta_j(x,a)|>D_v\}}.
\]
Indeed the two errors of size at most $D_v$ cost at most $2D_v$
together. The capped lengths have normalized integral $\er$
by~\eqref{eq:good}. The error terms have normalized integral $\er$
uniformly for any fixed labels, by $D_v\ge w\inftyind$,
\eqref{eq:grid} and~\eqref{eq:error}. The two ratios of coordinate
differences are reciprocals by~\eqref{eq:product}. Their integrated
absolute logarithms sum to four times the height in~\eqref{eq:dist-height}
by~\eqref{eq:pf}.
\end{proof}
\section{Dividing a shell into two parts}\label{sec:shell}
We want to use~\eqref{eq:good} on triples consisting of a pin and two
of its targets. Even when both legs are nonexceptional, their base
may be exceptional for many pins. We will first show that the exceptional
bases left on a shell contain no triangle. This will also let us rule
out a large contribution from a single target lying far outside the giant.

\subsection{Two counts of the possible pins}
For distinct $y,z\in Q$ put
\[
            T_x(y,z)=\int_\F\ind_C(x)\ind_C(y)\ind_C(z)\,d\mu.
\]
For a cell containing $x$, summing the two target indicators
counts a cell containing both targets twice. Subtracting the
indicator of separation removes the cells with only one target.
When $x$ is distinct from both targets,
\begin{equation}\label{eq:triple}
       2T_x(y,z)=K_{\fine}(x,y)+K_{\fine}(x,z)-\dist_x(y,z).
\end{equation}

\begin{lemma}\label{lem:triple}
For each distinct $y,z\in Q$, fewer than $e^{3r}$ labels $x\in Q$
satisfy $T_x(y,z)\ge\beta/2$.
\end{lemma}
\begin{proof}
Suppose there is a set $U$ of $m\ge e^{3r}$ such labels.
Average over $x\in U$, and put $p=|U\cap C|/m$.
On $a>\rc$ the contribution to the average of $T_x(y,z)$ is at most
\[
     q K(y,z)+\sqrt{K(y,z)}
                  \left(\int_{a>\rc}(p-a)^2\,d\mu\right)^{1/2}.
\]
On $a\le\rc$ use $p^2\le2\pi_U(C^2)+1/m^2$.
The occurrences containing $y,z$ have total $\mu$-measure $K(y,z)\ll1$.
Cauchy--Schwarz on those occurrences and~\eqref{eq:sq}, \eqref{eq:rough}
bound the combined average by $O(q+c_0^{1/4}+1/m)$.
Choose $c_0$ sufficiently small that this is less than $b_*/4$
for large $n$, contrary to~\eqref{eq:beta}.
\end{proof}

Call a base rich if it has at least $e^{3r}$ different pins in $Q$.
All such bases satisfy
\begin{equation}\label{eq:rich}
    h(b_{yz}/b_{y'z'})\ll V c_0^{1/4}
               \qquad ((y,z),(y',z')\text{ rich})
\end{equation}
by~\eqref{eq:base}, Lemma~\ref{lem:slope} and~\eqref{eq:rough}.
Consider an original shell at $x$ and three different targets $y,z,z'$,
all in $Q$, with $(y,z),(y,z')$ rich. If the legs to $z,z'$ are
nonexceptional, then
\[
      \frac{Z_z-Z_x}{Z_{z'}-Z_x}=\frac{b_{yz}}{b_{yz'}},
      \qquad \dist_x(z,z')\ll c_0^{1/4}+o(1)
\]
by~\eqref{eq:base} and Lemma~\ref{lem:dist}. Take $c_0$ small enough
that the latter bound is at most $b_*/4$. By~\eqref{eq:triple},
\eqref{eq:good} and~\eqref{eq:beta},
\begin{equation}\label{eq:two}
                       T_x(z,z')\ge\beta/2.
\end{equation}
This completes the choice of $c_0$. In particular the constants required
in its choice are independent of the number of subsequent restrictions.

\guide{Which legs to delete.} Consider only ordered legs between members of $Q$. Delete the exceptional
legs. For every exceptional base $(y,z)$ and every one of its pins $x\in Q$,
also delete the two legs to $y,z$ if the base is not rich or if
$T_x(y,z)\ge\beta/2$.
Denote the set of deleted legs by $\mathcal L$.
By Proposition~\ref{prop:pairs} and Lemma~\ref{lem:triple},
\begin{equation}\label{eq:deletelegs}
                   |\mathcal L|\ll n^2e^{-25r}(1+e^{3r})
                                      \ll n^2e^{-22r}.
\end{equation}
For any surviving target $y$ on a shell, all its surviving exceptional
partners $z$ have a rich base with $y$. By~\eqref{eq:two} any two
of these partners have a nonexceptional base with each other, since
otherwise their legs would have been deleted. Thus no three surviving
targets have all three bases exceptional.

\subsection{Targets that leave a giant early}
We need a bound for $B(y)$ from Section~\ref{sec:rows} even where
it is much larger than $D_v$. The tail estimate~\eqref{eq:tail} controls
a minimum for two labels. To use it for a single label we exploit the
preceding observation about triples of targets.

\begin{lemma}\label{lem:outside}
After removing $o(n)$ further labels from $Q$ we have, uniformly in $y\in Q$,
\begin{equation}\label{eq:outside}
             V^{-1}\ang{B(y)\ind_{\{B(y)>20D_v\}}}=\er.
\end{equation}
We keep the existing classification of pairs, rich bases and deleted legs.
\end{lemma}
\begin{proof}
By~\eqref{eq:deletelegs}, almost every ordered pair in $Q$ is a surviving
leg. The number of surviving legs in shells with fewer than three
surviving targets is at most $2\sum_xD_x(P)=o(n^2)$ by~\eqref{eq:delete}.
We consider a leg $(x,y)$ with two further surviving targets $z,z'$
on its shell. Choose these labels before considering any place or grid.

At places and grids where $b=B(y)>20D_v$, take $j$ attaining $S_j(y)=b$,
breaking ties by the smaller index. We first exclude the event
\begin{equation}\label{eq:pinout}
           B(x)>D_v\quad\text{or}\quad
           d_{\op}(x,y)>M_{\op}+D_v.
\end{equation}
For each fixed $y$ and realization, at most $3p_0n$ labels $x$ satisfy
this event by~\eqref{eq:width1}--\eqref{eq:width2}.
For the strict depth inequality use the cell just above the specified
level, possible because the list is finite.
By~\eqref{eq:height}, the normalized integral of $b$ on this event
and $b>20D_v$, averaged over all ordered distinct pairs in $Q$,
is $O(p_0)$. Hence outside $o(n^2)$ such pairs this integral is at most
$\sqrt{p_0}=\er$.

Off~\eqref{eq:pinout}, where $b>20D_v$, we have $d_j(x,y)\le M_j-b$.
Indeed, just after $y$ leaves the giant, $x$ still belongs to it.
For either of the other targets, say $z$, we have by~\eqref{eq:lowerdepth}
$d_i(x,z)\ge M_i-\max(D_v,B(z))$ for $i=1,2$.
Write $E_z$ for the sum of the absolute errors $|\Delta_i|$ exceeding
$D_v$ on the legs to $y,z$ in both coordinates.
By~\eqref{eq:he} the sums of the true depths on the two legs are equal.
Comparing the actual depths therefore gives
\[
       b\le5D_v+2\max(D_v,B(z))+E_z
            =7D_v+2(B(z)-D_v)_++E_z .
\]
In particular $(B(z)-D_v)_+\ge13b/40-E_z$, and likewise for $z'$.
We also have $(B(y)-D_v)_+\ge19b/20$.

Among $y,z,z'$ choose a nonexceptional pair, which exists by the
deletion rule. This choice depends only on the integrated tests.
The minimum for this pair in~\eqref{eq:tail} is at least
$13b/40-E_z-E_{z'}$ on the indicated places and grids.
The normalized integral of this minimum is $\er$ by~\eqref{eq:good},
and that of $E_z+E_{z'}$ is $\er$ by~\eqref{eq:grid} and~\eqref{eq:error}.
Adding the cost of~\eqref{eq:pinout} gives~\eqref{eq:outside} for all
but $o(n^2)$ ordered pairs. Its left hand side depends only on $y$,
so removing $o(n)$ labels suffices.
\end{proof}

\subsection{Proximity of two targets in a common cell}
We continue with the resulting $Q$, which still has size at least $n/2$.
For a shell with nonexceptional base we show that the cells containing
both targets but missing the pin have small total measure. Here the
alignment of the two levels in~\eqref{eq:joint-kernel} is essential.

\begin{lemma}\label{lem:newcontact}
Let $y,z$ be distinct surviving targets of a shell at $x$, with all
three labels in $Q$. If $(y,z)$ is nonexceptional, then
$\dist_x(y,z)=\er$.
\end{lemma}
\begin{proof}
Fix a place, grids and a coordinate $j$.
Let $l$ be the length of levels at which $y,z$ share a fine cell
excluding $x$. If $l>0$, then
\[
       l\le d_j(y,z)-d_j(x,y).
\]
By~\eqref{eq:product},
\begin{equation}\label{eq:swap}
 \gamma'=i_j(y,z)-i_j(x,y)=i_{\op}(y,z)-i_{\op}(x,z).
\end{equation}
For example, for $j=1$ one has
$(W_y-W_z)/(W_z-W_x)=(Z_z-Z_y)/(Z_y-Z_x)$.

Let $E$ be the sum of $B(a)\ind_{\{B(a)>20D_v\}}$ for $a=x,y,z$
and of $|\Delta_i|$ exceeding $D_v$ on the three pairs in both
coordinates. By~\eqref{eq:outside} and~\eqref{eq:grid}, $\ang{E}/V=\er$.
We have $l\le\gamma'+2D_v+E$ when $l>0$. Moreover,
\eqref{eq:lowerdepth} and~\eqref{eq:swap} give in both coordinates
\[
                   d_i(y,z)\ge M_i+\gamma'-22D_v-2E.
\]
For $s>D_v$ the parents in~\eqref{eq:joint-kernel} satisfy
the required size bound by~\eqref{eq:width2}. The local length
$L_{\rm joint}$ contributing to $J(y,z)$ is therefore at least
$(\gamma'-23D_v-2E)_+$. It follows that
\[
       l\le L_{\rm joint}+\min\{\ell_j(y,z),100D_v\}+3E .
\]
Indeed $l\le L_{\rm joint}+25D_v+3E$ when $l>0$,
and $l\le\ell_j(y,z)$ always. By~\eqref{eq:good}, integration
and summation over $j$ give
$K_{\fine}(y,z)-T_x(y,z)=\er$.
The two legs and the base all satisfy~\eqref{eq:good}.
Substitution in~\eqref{eq:triple} proves the lemma.
\end{proof}

\guide{Choosing the two parts.} We can now partition the surviving targets of each nonempty shell.
Choose one of them, $y$, and put it together with its nonexceptional
partners. Put its exceptional partners in a second part.
In the first part Lemma~\ref{lem:newcontact} and the triangle
inequality give diameter $\er$ for $\dist_x$. In the second part
every pair is nonexceptional by~\eqref{eq:two} and the deletion rule.
We have proved the following assertion.
\begin{proposition}\label{prop:parts}
After the deletions in~\eqref{eq:deletelegs}, the remaining targets
in $Q$ on each shell with pin in $Q$ can be divided into at most two
parts of $\dist_{x_e}$-diameter $\er$, uniformly over all shells.
\end{proposition}
\section{Restricting each part of a shell}\label{sec:thin}
The diameter in Proposition~\ref{prop:parts} controls the integral
of a variance. To estimate the square root of a proportion we also need
a uniform bound on the measure of the relevant occurrences. We obtain
it by thinning each fine cell before using it for restriction.

\subsection{Thinning the cells}
We use a shift of the level in one coordinate determined by the time
spent outside the giant in the other coordinate.

\begin{construction}\label{con:thin}
Fix an occurrence $C\in\F$ in coordinate $j$ at level $s$. Put
$\zeta=\sqrt q$. For $y\in C$ take the descendant
\[
                        C_y'=C_j(y,s+S_{\op}(y)).
\]
Discard $y$ if $|C_y'|\le (1-\zeta)|C|$.
The descendants of the remaining labels have size greater than $|C|/2$.
They intersect one another and hence are nested. Among the remaining
labels keep only those in the smallest of these descendants.
Call the resulting set $\widetilde C$, taking it to be empty if all
labels were discarded.
\end{construction}

For distinct $x,y\in\widetilde C$, both belong to each other's descendant.
In particular
\begin{equation}\label{eq:sharedshift}
          d_j(x,y)\ge s+\max\{S_{\op}(x),S_{\op}(y)\}.
\end{equation}
The loss in pair mass is small even though some occurrences could
lose all their labels.

\begin{lemma}\label{lem:thin}
One has
\begin{equation}\label{eq:thin}
     \int_\F[\pi(C^2)-\pi(\widetilde C^2)]\,d\mu
                         \ll\zeta+q/\zeta=\er .
\end{equation}
\end{lemma}
\begin{proof}
The last restriction in Construction~\ref{con:thin} loses at most
$\zeta|C|$ more labels. This costs at most $4\zeta\pi(C^2)$ per
occurrence. For the first restriction fix a place, grids, a coordinate
and a label $y$, and let $f(s)=|C_j(y,s)|$ and $S'=S_{\op}(y)$.
When $y$ is discarded at level $s$ in a fine cell,
\[
              f(s)\le\zeta^{-1}(f(s)-f(s+S')) .
\]
The left side bounds the number of possible partners of $y$.
Since $f$ is nonincreasing and $f(s)\le qn$ here, we can integrate
the right side over all levels after replacing $f$ by
$\min\{qn,f\}$. The resulting integral is at most $qnS'/\zeta$
by translation, using the two limits at infinity.
Sum over the labels, coordinates and both orders of the pair.
After division by $n(n-1)V$ and integration over places and grids,
the contribution is $O(q A_0/(\zeta V))$, as required.
\end{proof}

\subsection{An estimate valid on every subset of a part}
Keep the two sets $F_e$ and $\F_e$ distinct. The former consists of
targets. The latter, defined below, consists of cell occurrences.
Its bounded measure is what will permit Cauchy--Schwarz in the proof of
Proposition~\ref{prop:contract}.
For a shell $e$ let $\F_e$ be the occurrences in $\F$ with pin
$x_e\in C$ for which the opposite cell of $x_e$ at the level
$s'=h_e-s+2\inftyind$ is not a giant. By~\eqref{eq:interval},
$\mu(\F_e)\ll1$ uniformly. Suppose $x_e,y\in\widetilde C$ for
$y\in F_e$. Adding~\eqref{eq:sharedshift} to~\eqref{eq:lowerdepth}
in the other coordinate gives
\[
       h_e+\Delta_1(x_e,y)+\Delta_2(x_e,y)\ge s+M_{\op}.
\]
Thus $s'\ge M_{\op}$, strictly at infinity, with equality possible
only on a null set of levels at finite places. Hence every such hit
comes from $\F_e$, up to a null set.

\begin{proposition}\label{prop:contract}
For every nonempty subset $B$ of one of the parts in
Proposition~\ref{prop:parts}, uniformly in the pin, shell and subset,
\begin{equation}\label{eq:contract}
      \int_\F\ind_{\widetilde C}(x_e)\sqrt{|B\cap\widetilde C|}\,d\mu
                      \le(\beta+\er)\sqrt{|B|}.
\end{equation}
\end{proposition}
\begin{proof}
Write $p=|B\cap C|/|B|$ for the proportion in the original cell.
By the observation preceding the proposition, after division by
$\sqrt{|B|}$ the left hand side is at most
$\int_{\F_e}\sqrt p\,d\mu$.
Averaging the estimate for the surviving legs in~\eqref{eq:good} gives
\[
       \int_{\F_e}p\,d\mu
            \le \E_{y\in B} K_{\fine}(x_e,y)=\beta+\er.
\]
For independent uniform $y,z\in B$, by~\eqref{eq:dist},
\[
       2\int_{\F_e}p(1-p)\,d\mu
             \le\E_{y,z}\dist_{x_e}(y,z)=\er .
\]
The latter estimate uses only the diameter of the part.
Now $\sqrt p-p\le\sqrt{p(1-p)}$. Apply Cauchy--Schwarz on
$\F_e$ and use its bounded measure.
\end{proof}
\section{Iterating until the first size crossing}\label{sec:stop}
We now prove Theorem~\ref{thm:main}. The measure on cells is not a
probability. We will keep track of the mass of pairs that survive an
intersection, and integrate each path only up to its stopping step.

\subsection{Mass of pairs reaching a smaller set}
The factor $\beta$ occurs twice. A typical pair has fine overlap
$\beta+\er$ by~\eqref{eq:good}, and the square-root cost of a part
is multiplied by at most $\beta+\er$ in~\eqref{eq:contract}.
Dividing the measure by $\beta$ puts both comparisons on the same
scale. On the fine occurrences use the finite measure
$d\sigma=\beta^{-1}\ind_\F\,d\mu$. By~\eqref{eq:one},
for $U\subset Q$ of size $m\ge n^{1/2}$ we have
\begin{equation}\label{eq:step}
                \int\pi_U(\widetilde C^2)\,d\sigma\le1+\er .
\end{equation}
The same holds with $C$ in place of $\widetilde C$.

\begin{lemma}\label{lem:slow}
There is a constant $c_1>0$ such that for every such $U$,
\begin{equation}\label{eq:slow}
  \int_{\{|U\cap\widetilde C|/m> e^{-r/2}\}}
                   \pi_U(\widetilde C^2)\,d\sigma\le1-c_1 .
\end{equation}
\end{lemma}
\begin{proof}
Thinning can only decrease the left hand side. Consider the original
fine cells with $a\le e^{-r}$. By~\eqref{eq:quantile} these carry
$\nu$-mass at least $c_0-O(e^{-r})$, since $q\ge e^{-r}$ and
the small giant complements contribute $O(e^{-r})$.
Their integrated pair mass under $\pi_U$ with respect to $\mu$
differs from this by $o(1)$ by~\eqref{eq:tv} and~\eqref{eq:medium}.
On this family, if $p=|U\cap C|/m>e^{-r/2}$ and $a>\scut$, then
$\pi_U(C^2)\le p^2\le4(p-a)^2$. If $a\le\scut$ use the small-cell
pair term in~\eqref{eq:sq}. By~\eqref{eq:medium} the sum of these
two contributions is $o(1)$. Thus the original cells with $p\le e^{-r/2}$
have integrated pair mass at least $c_0-o(1)$ with respect to $\mu$.
Use~\eqref{eq:one} and divide by $\beta\le1$ to obtain~\eqref{eq:slow},
for example with $c_1=c_0/4$.
\end{proof}

\begin{construction}\label{con:stop}
Fix $\gamma=1/20$, $K_0'=12/c_1$ and $d=\lceil K_0'/\rho\rceil$.
Starting at $U_0=Q$, for a sequence of fine occurrences put
\[
                 U_j=U_{j-1}\cap\widetilde C_j .
\]
Stop at the first $j$ for which $|U_j|\le n^{1-\gamma}$, or at $d$
if no earlier crossing occurs. Denote the stopping step by $\tau$.
For a nonnegative function of the stopped path write
\[
      \int_{\stp} f
       =\sum_{j=1}^d
          \int\ind_{\{\tau=j\}} f(C_1,\ldots,C_j)\,d\sigma^{\otimes j}.
\]
The event $\{\tau=j\}$ is determined by the first $j$ occurrences.
\end{construction}

We measure a path by the mass of distinct pairs in its last set.
In particular we do not need a lower bound on the effect of thinning
for each individual intermediate set.

\begin{lemma}\label{lem:cross}
The mass of paths reaching the size threshold satisfies
\begin{equation}\label{eq:cross}
     \int_{\stp}\ind_{\{|U_\tau|\le n^{1-\gamma}\}}
                      \pi_Q(U_\tau^2)\ge 1-o(1).
\end{equation}
\end{lemma}
\begin{proof}
First, for a fixed distinct pair $y,z\in Q$ let
\[
        k'(y,z)=\int\ind_{\widetilde C}(y)\ind_{\widetilde C}(z)\,d\sigma .
\]
It is bounded uniformly by $K(y,z)/\beta\ll1$.
By~\eqref{eq:good} the corresponding unthinned integral is
$1+\er$ outside $O(n^2e^{-25r})$ pairs.
The mean loss in thinning is $\er$ by~\eqref{eq:thin}, since
$\pi_Q\ll\pi$ and $\beta\gg1$. Hence
\begin{equation}\label{eq:deficit}
                 \E_{\pi_Q}(1-k')_+=\er .
\end{equation}
If $k'>0$, draw $d$ independent occurrences with the probability law
$\ind_{\{y,z\in\widetilde C\}}\,d\sigma/k'$. Under this law,
\[
    \int_{\stp}\ind_{\{y,z\in U_\tau\}}
        =\sum_{j=1}^d(k')^j\Pr(\tau=j)
        =\E (k')^\tau\ge 1-d(1-k')_+.
\]
The inequality also holds for $k'=0$.
Averaging and using~\eqref{eq:deficit} and $d=O(\rho^{-1})$ gives
total stopped pair mass at least $1-o(1)$.

To bound paths with $|U_d|>n^{1-\gamma}$, call a step rapid if
$|U_j|/|U_{j-1}|\le e^{-r/2}$ and attach to it a factor $1/2$.
At each set before the crossing, the integral of the resulting
relative pair mass is at most
\[
       \tfrac12(1+\er)+\tfrac12(1-c_1)\le1-c_1/3
\]
by~\eqref{eq:step} and~\eqref{eq:slow}. The relative masses multiply,
since $\pi_Q(U_j^2)=\pi_Q(U_{j-1}^2)\pi_{U_{j-1}}(\widetilde C_j^2)$.
The weighted mass of paths still above the threshold at time $d$
is at most $(1-c_1/3)^d$ by successive integration.
Such paths have at most $2u/r=2/\rho$ rapid steps.
Their unweighted pair mass is thus at most
$2^{2/\rho}(1-c_1/3)^d=o(1)$ by the choice of $d$.
\end{proof}

\subsection{Deleted legs on the stopped paths}
Few legs are deleted in~\eqref{eq:deletelegs}, but we must still
bound their contribution after repeated intersections. Here $d$ is
the maximum number of restrictions in Construction~\ref{con:stop}.
The factor $d$ may be large compared with $r$. A constant bound on
$k'$ raised to the $d$th power would therefore be insufficient to control
the legs in~\eqref{eq:deletelegs}. Instead we pair two paths before
their last steps.

\begin{lemma}\label{lem:likelihood}
For $0\le j<d$ put
\[
 W_j(y,z)=\int\ind_{\{|U_j|>n^{1-\gamma}\}}
             \ind_{\{y,z\in U_j\}}\,d\sigma^{\otimes j},
                    \qquad W_0(y,z)=1 \quad(y,z\in Q).
\]
Then $\E_{\pi_Q}W_j^2\le1+o(1)$ uniformly in $j$.
\end{lemma}
\begin{proof}
By~\eqref{eq:step}, $\E_{\pi_Q}W_j\le(1+\er)^j=1+o(1)$.
On each path counted in $W_j$ we have
$\pi_Q(U_j^2)\gg n^{-2\gamma}$.
The product measure of these paths, before weighting by pairs,
is therefore $O(n^{2\gamma})$.

On expanding the square, each pair of paths contributes the pair
mass of the intersection of their last sets. Intersections of size
less than $n^{1-4\gamma}$ contribute in total
$O(n^{4\gamma}n^{-8\gamma})=o(1)$.
For the other intersections, concatenate the two lists of occurrences.
Every intermediate set in the resulting list has size at least
$n^{1-4\gamma}>n^{1/2}$, since it contains the final intersection.
Drop all other restrictions. By~\eqref{eq:step} iterated over this
list, their contribution is at most $(1+\er)^{2j}=1+o(1)$.
\end{proof}

For each stopping length $j+1$, just before the last step the path
is still above the threshold. Drop the stopping condition at that last
step for an upper bound. Integrating the last occurrence costs at most
$\sup_{y\ne z}k'(y,z)\ll1$ for any fixed distinct pair.
By Cauchy--Schwarz, \eqref{eq:deletelegs} and Lemma~\ref{lem:likelihood},
\begin{equation}\label{eq:bad}
 \begin{aligned}
  \int_{\stp}\pi_Q(\mathcal L\cap U_\tau^2)
     &\ll \sum_{j<d}\E_{\pi_Q}[\ind_{\mathcal L}W_j]\\
     &\ll d e^{-11r}=o(g).
 \end{aligned}
\end{equation}
Here $d\ll u/r$, $r\ge t$, $g=e^{-t}$, and $r/\log(10+u)\to\infty$.

\subsection{The contradiction}
\guide{Lower bound from extremality.} Each stopped set contributes its moment multiplied by the
fraction of ordered pairs of $Q$ that it retains. For a lower bound
we may keep just the paths that cross the size threshold.
By~\eqref{eq:ext} and~\eqref{eq:cross},
\begin{equation}\label{eq:lowerend}
   \int_{\stp}\pi_Q(U_\tau^2)g(U_\tau)
      \ge (1-o(1))g
         \left(\frac{10+u}{10+(1-\gamma)u}\right)^A .
\end{equation}
The ratio on the right raised to the power $A$ tends to infinity.

\guide{Upper bound from the shell decomposition.} For the upper bound write the numerator of
$\pi_Q(U^2)g(U)$ over the denominator $|Q|(|Q|-1)$ as
$\sum_{e:x_e\in U}\sqrt{|F_e\cap U|}$.
Split each shell into its surviving parts from Proposition~\ref{prop:parts}
and one singleton per deleted leg. This can only increase the sum
by subadditivity. The singletons contribute $o(g)$ after integration and
division by $|Q|(|Q|-1)$ by~\eqref{eq:bad}.

\guide{Iterating the one-step estimate.} For a surviving part $B$ at pin $x$ define
$f_B(U)=\ind_U(x)\sqrt{|B\cap U|}$. By~\eqref{eq:contract} applied to
$B\cap U$, for every $U\subset Q$ we have
\[
             \int f_B(U\cap\widetilde C)\,d\sigma
                  \le (1+\epsilon_n)f_B(U),
             \qquad 0\le\epsilon_n=\er ,
\]
where the inequality also holds when $B\cap U$ is empty.
By backwards induction the integral over all continuations of a
prefix of length $j$ is at most $(1+\epsilon_n)^{d-j} f_B(U_j)$.
At a stopped prefix the value is just $f_B(U_j)$.
At a continuing prefix apply the displayed inequality once to the
bound for its children. In particular
\[
       \int_{\stp} f_B(U_\tau)\le (1+\epsilon_n)^d f_B(Q)
                          =(1+o(1))f_B(Q).
\]
\guide{Comparing the bounds.} Initially the sum of $\sqrt{|B|}$ over the at most two parts of a
shell is at most $\sqrt{2k_e}$. The total initial sum is therefore
at most $\sqrt2\,n(n-1)g$. Since $|Q|\ge n/2$,
the entire left hand side of~\eqref{eq:lowerend} is $O(g)$, a contradiction.
This proves Theorem~\ref{thm:main}.\qed
\clearpage\appendix
\section{Points on a low-degree curve}\label{sec:curve}

Section~\ref{sec:extremal} uses only the theorem below from this
appendix. A curve removed there may be a union of many components,
so the implied constant must be independent of the components and
their degrees. In this appendix $m$ counts the points of the set
on the curve. The notation $Q$ below denotes a quadratic form.

\begin{theorem}\label{thm:curve}
Let~$P\subset\R^2$ consist of~$m\ge2$ points. Suppose that~$P$ lies in the zero set of a
nonzero, possibly reducible, real polynomial of total degree at most~$m^{0.005}$. Then,
with an absolute implied constant,
\begin{equation*}
 \max_{x\in P}D_x(P)=\max_{x\in P}\#\{\,|x-y|\mid y\in P,\ y\ne x\,\}\gg m\,.
\end{equation*}
\end{theorem}

We will retain~$\gg m^2$ ordered pairs of distinct points and count the
triples~$(x,y,z)$ for which both~$(x,y)$ and~$(x,z)$ are retained and~$|x-y|=|x-z|$. A
bound of~$O(m^2)$ for this count suffices by Cauchy--Schwarz.

For each retained pair~$(x,y)$ we set aside~$z=y$ and a bounded number of choices of~$z$
arising from symmetries of lines or circles. For the remaining triples we rule out the
local additive relation in the version of the Elekes--Szab\'o theorem proved by Raz,
Sharir and de Zeeuw~\cite[Theorem~1.1]{curve:rsz}. We then count directly on the product
of the supporting curves, keeping track of the total degree.

\guide{How the count is organized.}
The geometric part separates lines, circles and the remaining
supports. Lemma~\ref{curve:lines} treats lines. For nonlinear supports,
Lemma~\ref{curve:param} turns a local additive relation into one of
two rational parametrizations, and Lemma~\ref{curve:nonlinear}
excludes both in the cases needed here. Proposition~\ref{curve:count}
then bounds the number of triples on the nonadditive components.
The final subsection returns to real points and counts the retained
pairs in each of the three cases.
\subsection{The isosceles equation}

We use the complex bilinear extension of the Euclidean scalar product and
put~$Q(w)=w\cdot w$. A \emph{support} is an irreducible complex affine plane curve
defined over~$\R$ with a smooth real arc. For supports~$X,M,N$ containing the pin and
the two targets respectively, the equation is
\begin{equation}\label{curve:iso}
 F(x,y,z)=Q(y)-Q(z)-2x\cdot(y-z)=0,\qquad
 (x,y,z)\in X\times M\times N\,.
\end{equation}
On smooth charts take separate local parameters~$t,u,v$ on~$X,M,N$. We use subscripts
on~$F$ for the derivatives in these parameters. At a point where all three derivatives
are nonzero, we say that~\eqref{curve:iso} is \emph{locally additive} if on a complex
neighbourhood it is equivalent to
\begin{equation}\label{curve:additive}
 \lambda(t)+\mu(u)+\nu(v)=0
\end{equation}
for holomorphic functions with nonvanishing derivatives. This condition is unchanged by
separate invertible changes of parameters. On a graph~$t=t(u,v)$ it implies
\begin{equation}\label{curve:ratio}
 \frac{t_u}{t_v}=\frac{F_u}{F_v}=\frac{\mu'(u)}{\nu'(v)}\,.
\end{equation}
We call a surface component \emph{nonadditive} if the three derivatives are generically
nonzero on it and it has no such germ. We will need only triples on three lines, on
three circles, or on three supports that are neither lines nor circles.

\begin{lemma}\label{curve:lines}
Suppose that~$X,M,N$ are lines, that neither target line is perpendicular to~$X$, and
that~$M,N$ are distinct and are not reflections of one another in~$X$.
Then~\eqref{curve:iso} defines an irreducible nonadditive surface.
\end{lemma}

\begin{proof}
After a rigid motion we can write
\begin{equation*}
 x=(t,0),\qquad y=(u,hu+p),\qquad z=(v,kv+q)\,.
\end{equation*}
Set~$a(u)=u^2+(hu+p)^2$ and~$b(v)=v^2+(kv+q)^2$. The two polynomials differ, since
equality would give identical or opposite height functions. Thus~$2t(u-v)=a(u)-b(v)$ is
primitive and linear in~$t$, hence irreducible.

For~$u\ne v$ the ratio~$t_u/t_v$ is
\begin{equation*}
 \frac{a'(u)(u-v)-a(u)+b(v)}{a(u)-b(v)-b'(v)(u-v)}\,.
\end{equation*}
With~$A=1+h^2$ and~$B=1+k^2$, the leading homogeneous parts of the numerator and denominator are
\begin{equation*}
 Au^2-2Auv+Bv^2,\qquad Au^2-2Buv+Bv^2\,.
\end{equation*}
Thus~$t_u,t_v$ are generically nonzero, as is~$F_t=-2(u-v)$. Since both pure squares
occur in each leading part, neither polynomial can have a nonconstant factor in just one
variable. If the ratio separated as in~\eqref{curve:ratio}, its factors could be chosen
rational by fixing each variable in turn at a generic value. The reduced numerator and
denominator would then have only one-variable factors. The ratio must therefore be
constant, and comparison of the~$u^2$ coefficients gives the constant~$1$. Evaluating
the two polynomials at~$u=v$ now gives~$a=b$, a contradiction.
\end{proof}

\subsection{Parametrizations from a local additive relation}

The perpendicular bisector of two targets can meet a nonlinear pin curve at several
points. The derivative ratio in~\eqref{curve:ratio} supplies a second linear equation
for the pin. We will use these two equations to express the pin rationally on a product
of two curves.

\begin{lemma}\label{curve:param}
Let~$X,M,N$ be nonlinear supports, and suppose that if~$M=N$, this common support is not
a circle. Restrict~\eqref{curve:iso} to the smooth loci of the supports, with~$y\ne z$
and~$x$ different from the centre of any target circle. Every component meeting this
open set is a surface on which~$F_t,F_u,F_v$ are generically nonzero.

If one such component admits a locally additive germ, there exist nonconstant rational
maps~$\mathbf x,\mathbf y,\mathbf z$ from~$\PP^1$ to the three respective supports such
that
\begin{equation}\label{curve:identity}
 Q(\mathbf y(p))-Q(\mathbf z(q))
 =2\mathbf x(p\star q)\cdot\big(\mathbf y(p)-\mathbf z(q)\big)\,.
\end{equation}
Either~$p\star q=p+q$ and the targets have polynomial coordinates, or~$p\star q=pq$ and
the targets have Laurent polynomial coordinates.
\end{lemma}

\begin{proof}
The goal is to find parameters on the two target curves for which
the pin depends only on their sum or product. Steps~1 and~2 recover
the pin from the moving bisector. Step~3 factors the pin map through
a curve. In Steps~4 and~5 the poles of the target coordinates
determine the curve and the two possible parameter laws.

\guide{Step 1. The perpendicular bisectors.}
On the indicated open set we have one nontrivial equation on a smooth threefold. Every
component has dimension two. Each projection to two supports has finite fibres. In fact,
for fixed distinct~$y,z$ the pin lies on a line, and for fixed~$x$ and one target the
other lies on a circle. Neither section can contain the remaining support. A circle of
squared radius zero over~$\C$ is a union of lines. Thus every pair projection is
dominant.

At a smooth target~$y$, the condition~$F_u=0$ places~$x$ on the normal line at~$y$.
Dominance onto~$X\times M$ excludes this condition generically, and the same argument
on~$X\times N$ applies to~$F_v$.

The map sending~$(y,z)$ to the line~$F(\,\cdot\,,y,z)=0$ has generic rank two in the
dual plane. To see this, work first on real arcs. A given bisector~$H$ determines~$z$
from~$y$ by reflection, so its fibre is finite by B\'ezout unless reflection in~$H$
carries~$M$ to~$N$. For distinct circles the centres determine at most one such axis. If
one target is a circle and the other is not, there is none.

For a nonlinear noncircular~$M$, two parallel axes carrying~$M$ to~$N$ would give by
composition a nonzero translation preserving~$M$. Its iterates on one point would give
infinitely many collinear points of~$M$. Infinitely many axes would therefore have
infinitely many directions. Composing their reflections with one fixed reflection
from~$N$ to~$M$ would give infinitely many rotations preserving~$M$. The commutator of
two rotations is a translation, hence in this case the identity. Commuting nonidentity
rotations have the same centre, since each preserves the unique fixed point of the
other. The orbit of a real point off that centre would meet one circle infinitely often,
contradicting B\'ezout.

The bisector varies even with one target fixed. On a real open set avoiding the finitely
many exceptional axes all fibres are finite. If the maximum rank there were below two,
the constant rank theorem near a point of maximum rank would give a positive-dimensional
fibre. Hence the complex algebraic map has generic rank two. The tangent lines to~$X$
form at most a one-dimensional family. Since the projection to~$M\times N$ is dominant,
the bisector is generically transverse to~$X$, which gives~$F_t\ne0$ generically.

\guide{Step 2. A rational pin map.}
Suppose~\eqref{curve:additive} holds on a germ. We may move to a generic point of the
germ and take linear projections as parameters~$t,u,v$. The ratio~$R=F_u/F_v$ is
algebraic over~$\C(u,v)$ by generic finiteness of the projection to the two targets. On
the local graph,~\eqref{curve:ratio} gives
\begin{equation*}
 R(u,v)=\frac{R(u,v_0)R(u_0,v)}{R(u_0,v_0)}=A(u)B(v)\,.
\end{equation*}
The two factors are algebraic in their respective variables. Indeed a polynomial
equation for~$R$ remains nontrivial on each of the two slices through a generic base
point~$(u_0,v_0)$.

We adjoin the two factors to~$\C(M)$ and~$\C(N)$ separately, using the chosen analytic
branches. Let~$U,V$ be the smooth projective curves of these two function fields, which
exist by the curve and function field correspondence
over~$\C$~\cite[Tag~0BY1]{curve:stacks}. We regard the targets as rational
maps~$y:U\dashrightarrow M$ and~$z:V\dashrightarrow N$. On the product~$U\times V$
consider the two equations in the pin coordinates
\begin{equation*}
 F=0,\qquad F_u-A(u)B(v)F_v=0\,.
\end{equation*}
The coefficient vectors of~$F_u,F_v$, taken modulo that of~$F$ as affine linear forms,
are independent by the rank computation in Step~1. Hence these two equations are
independent. Their linear parts are independent as well, since they have a common finite
solution on the germ. Cramer's rule expresses both pin coordinates rationally
on~$U\times V$. They agree with the given pin on a nonempty analytic open set, so the
resulting map has dense image in~$X$ and satisfies~\eqref{curve:iso} identically.

\guide{Step 3. A vector field on a curve.}
Write~$\mathcal L=\C(U\times V)$. The derivatives in~$u,v$ extend uniquely to the finite
separable extensions~$\C(U)/\C(u)$ and~$\C(V)/\C(v)$. The two commuting rational vector
fields
\begin{equation*}
 D_U=A^{-1}\partial_u,\qquad D_V=B\partial_v
\end{equation*}
satisfy~$D_Ut=D_Vt\ne0$ by~\eqref{curve:ratio}. Their difference~$D$
annihilates~$\C(X)\subset \mathcal L$, since the pin coordinates are algebraic
over~$\C(t)$ and the characteristic is zero.

The field~$K=\ker D$ contains~$\C(X)$ and has transcendence degree one. Indeed, if it
contained a transcendence basis of~$\mathcal L$, the derivation~$D$ would be zero,
whereas~$D(u)=A^{-1}$. Also~$K$ is finite over~$\C(X)$. For~$r\in \mathcal L$
transcendental over~$\C(X)$, adjoining~$r$ to a finite subextension of~$K/\C(X)$
preserves its degree, so all such degrees are bounded by the finite degree~$[\mathcal
L:\C(X)(r)]$. We can thus write~$K=\C(G)$ for a smooth projective curve~$G$. The
inclusions~$\C(X)\subset K\subset \mathcal L$ give rational maps
\begin{equation*}
 h:U\times V\dashrightarrow G,\qquad
 \mathbf x:G\dashrightarrow X,\qquad x=\mathbf x\circ h\,.
\end{equation*}
Since~$D_U,D_V$ commute with~$D$, they preserve~$K$ and induce the same nonzero rational vector field~$\xi$ on~$G$.

We claim that~$\xi$ is regular. The map~$h$ is regular away from finitely many points.
Indeed the local ring at each codimension-one point of the smooth surface is a discrete
valuation ring and~$G$ is proper, so~$h$ extends near each such
point~\cite[Tag~0BX7]{curve:stacks}. For general~$\eta_0\in U$, the whole
slice~$\{\eta_0\}\times V$ thus avoids indeterminacy points and the poles of~$D_U$. The
restriction~$h_{\eta_0}:V\to G$ is nonconstant since~$D_Vt\ne0$ generically, and hence
surjective. Along the slice,~$dh(D_U)$ is a regular section of~$h_{\eta_0}^*T_G$ equal
to~$h_{\eta_0}^*\xi$. In a local frame the coefficient of this pullback is the
coefficient of~$\xi$ composed with~$h_{\eta_0}$. A pole would persist even at a
ramification point, proving the claim.

\guide{Step 4. Poles of the targets.}
Choose a pole~$\eta_*\in U$ of at least one coordinate of~$y$, which exists since~$y$ is
nonconstant on a projective curve. We show that~$h$ is constant along~$\{\eta_*\}\times
V$. Otherwise~$\mathbf x(h(\eta_*,\cdot))$ has dense image in~$X$ and is finite at a
general point of~$V$. Take the largest pole order among~$Q(y),y_1,y_2$ at~$\eta_*$ and
let~$c_0,c_1,c_2$ be the coefficients at this order in a local parameter. Comparing
coefficients in~\eqref{curve:iso} gives
\begin{equation*}
 c_0-2(c_1,c_2)\cdot\mathbf x(h(\eta_*,\cdot))=0\,.
\end{equation*}
The coefficients are not all zero, contradicting nonlinearity of~$X$. Thus~$h$ is
constant along the slice. The same proof applies to every pole of either target on its
own factor.

Since~$D_V$ is tangent to the slice,~$dh(D_V)$ vanishes at its general point.
But~$dh(D_V)=h^*\xi$, so~$\xi$ has a zero. A smooth projective complex curve carrying a
nonzero regular vector field with a zero has genus zero~\cite[Tag~0E67]{curve:stacks}.
Hence~$G$ is isomorphic to~$\PP^1$ over~$\C$~\cite[Tag~0C6U]{curve:stacks}.

\guide{Step 5. The two parameters.}
On~$\PP^1$ a nonzero regular vector field has a zero divisor of degree two. After a
M\"obius change of coordinate~$s$, it is either~$c\partial_s$ or~$cs\partial_s$,
with~$c\ne0$, according as it has one double zero or two simple zeros. Indeed its
coefficient in the affine chart is a polynomial of degree at most two by regularity at
infinity. We place a double zero at infinity, or the two simple zeros at zero and
infinity.

Regard~$h$ in this coordinate as a rational function. In the first case~$D_Uh=c$ and in
the second~$D_Uh=ch$. Fix a general~$\zeta_0\in V$ and
put~$\alpha(\eta)=h(\eta,\zeta_0)$. Then~$h-\alpha$ in the first case and~$h/\alpha$ in
the second have zero~$D_U$ derivative. The resulting function is constant
on~$U\times\{\zeta\}$ for general~$\zeta$. Evaluating it at a fixed general point of~$U$
gives a rational function~$\beta(\zeta)$. Thus
\begin{equation*}
 h(\eta,\zeta)=\alpha(\eta)\star\beta(\zeta)\,,
\end{equation*}
where~$\star$ is addition or multiplication, respectively. Both factors are nonconstant
since the two derivatives of~$t$ are nonzero generically.

We show that~$y$ depends rationally on~$\alpha$. Two points of a general fibre
of~$\alpha$ give the same pin as~$\zeta$ varies. If their targets differed, subtraction
of the two identities~\eqref{curve:iso} would place a dense subset of~$X$ on the
bisector of those targets. Thus the targets agree. The image curve of~$(\alpha,y)$
projects generically one-to-one onto~$\PP^1$, hence birationally in characteristic zero.
We obtain~$y=\mathbf y\circ\alpha$ and, by interchanging the factors,~$z=\mathbf
z\circ\beta$.

In the additive case a pole of~$\mathbf y$ at any finite~$p$ would give a pole of~$y$
over~$p$, since~$\alpha$ is surjective. Yet on this slice~$h=p+\beta$ is nonconstant,
contrary to Step~4. In the multiplicative case the same argument uses~$h=p\beta$
for~$p\ne0,\infty$. The same restriction holds for~$\mathbf z$. The target coordinates
are therefore polynomial or Laurent polynomial, respectively. Since~$\alpha,\beta$ vary
independently, substitution in~\eqref{curve:iso} gives~\eqref{curve:identity}.
\end{proof}

\subsection{Excluding the parametrizations}

We compare coefficients in~\eqref{curve:identity} with the parameter of the pin held
fixed. In the polynomial case the two highest powers suffice. In the Laurent case we
will also use the relation between the two ends of a parametrized real curve.

\begin{lemma}\label{curve:nonlinear}
Suppose either that~$X,M,N$ are circles with~$M\ne N$, or that~$X,M,N$ are nonlinear
supports and none is a circle. Every component meeting the open set of
Lemma~\ref{curve:param} is nonadditive.
\end{lemma}

\begin{proof}
An additive germ would give~\eqref{curve:identity} by Lemma~\ref{curve:param}. We exclude the two operations separately.

\guide{Addition.}
Put~$t=p+q$, $u=p$, $Y(u)=\mathbf y(u)$ and~$W(w)=\mathbf z(-w)$, so that the second
target is~$W(u-t)$. Each target polynomial has a leading vector~$a$ with~$Q(a)\ne0$.
Indeed its map from~$\PP^1$ to the projective closure of the target curve is surjective
and only the parameter at infinity maps to infinity. The unique point of the curve at
infinity is therefore fixed by conjugation and cannot be isotropic, that is, a direction
on which~$Q$ vanishes.

Let~$\ell$ be the larger target degree. The right side of~\eqref{curve:identity} has
degree at most~$\ell$ in~$u$. Comparing the coefficients of~$u^{2\ell}$ on the left, we
see that both degrees equal~$\ell$ and that~$Q$ takes the same nonzero value~$a_0$ on
the two leading vectors. Since the targets are nonlinear,~$\ell\ge2$. The coefficient
of~$u^{2\ell-1}$ on the left has linear term~$2\ell a_0t$ in~$t$,
whereas~$2\ell-1>\ell$. This is impossible.

\guide{Multiplication.}
Put~$t=pq$, $u=p$, $Y(u)=\mathbf y(u)$ and~$W(w)=\mathbf z(1/w)$. For a vector~$a$
write~$a^\pm=a_1\pm i a_2$, so that~$Q(a)=a^+a^-$. With~$A_Y=Y^+Y^-$ and~$A_W=W^+W^-$ we
obtain
\begin{equation}\label{curve:laurent}
 \begin{aligned}
 A_Y(u)-A_W(u/t)
   &=\mathbf x^+(t)\big(Y^-(u)-W^-(u/t)\big)\\
   &\quad+\mathbf x^-(t)\big(Y^+(u)-W^+(u/t)\big)\,.
 \end{aligned}
\end{equation}
Use a subscript~$j$ for the coefficient of exponent~$j$ in a Laurent polynomial.
Comparing constant coefficients in~$u$ gives an affine linear relation on the pin curve.
As~$X$ is nonlinear, we have
\begin{equation}\label{curve:constants}
 Y_0=W_0,\qquad A_{Y,0}=A_{W,0}\,.
\end{equation}

If the target curves are circles, subtraction of each centre gives two Laurent
polynomials in split coordinates whose product is a nonzero constant. They are therefore
nonconstant monomials of opposite exponents. Thus~$Y_0,W_0$ are the centres, and
subtracting the squared norm of the centre from the corresponding constant coefficient
of~$A_Y,A_W$ gives the squared radius. By~\eqref{curve:constants} the circles coincide,
contrary to~$M\ne N$.

It remains to treat three nonlinear noncircular supports. We will deduce that~$X$ is a circle.

\guide{Conjugate directions at infinity.}
For a Laurent polynomial parametrization~$B$ of a real irreducible curve, suppose one
direction at infinity is isotropic. Its conjugate is the other isotropic direction.
Only~$0,\infty$ in the parameter line can map to infinity, so both occur, one above each
direction. The parametrization factors through a surjective morphism from~$\PP^1$ to the
normalization of the projective curve. This normalization has genus zero by
Riemann--Hurwitz~\cite[Tag~0C1B]{curve:stacks} and has exactly two points above
infinity.

Choose a coordinate~$\tau$ on the normalization taking these two points to~$0,\infty$.
In the original parameter~$u$, the function~$\tau$ has zeros and poles only
at~$0,\infty$, hence~$\tau=\gamma u^k$ with~$\gamma\ne0$ and~$k\ne0$. Conjugation on the
normalization interchanges the two points, so it acts by~$\tau\mapsto b/\overline{\tau}$
for some~$b\ne0$. In the coordinate~$\tau$, if the plus coordinate is~$\sum a_j\tau^j$,
then the minus coordinate is~$\sum\overline{a_j}\,\overline b^{\,j}\tau^{-j}$.
Consequently, also in the parameter~$u$,
\begin{equation}\label{curve:reality}
 B_0\in\R^2,\qquad
 \{j\mid B_j^+\ne0\}=-\{j\mid B_j^-\ne0\}\,.
\end{equation}

\guide{The highest exponents.}
Let~$\ell$ be the largest absolute exponent occurring in either target. We may
interchange~$Y,W$ by replacing~$(u,t)$ with~$(u/t,1/t)$, and we may invert both target
parameters by replacing~$(u,t)$ with~$(1/u,1/t)$. After these changes if
needed,~$Y_\ell\ne0$. For~$|j|>\ell$, comparison in~\eqref{curve:laurent}
gives~$A_{Y,j}=t^{-j}A_{W,j}$ for variable~$t$, so both coefficients vanish. Hence the
split coordinate of~$Y$ opposite to one attaining exponent~$\ell$ has no positive
exponent. Otherwise their product would contain an exponent greater than~$\ell$. We have
found an isotropic direction at infinity.

By~\eqref{curve:reality} the common vector in~\eqref{curve:constants} is real. Translate
all three curves by its negative and keep the notation in~\eqref{curve:laurent}.
Now~$Y_0=W_0=0$. Inverting the parameters if necessary, we may assume that~$Y^+$ has
only positive exponents and~$Y^-$ only negative ones, with~$Y_\ell^+Y_{-\ell}^-\ne0$. In
particular~$A_{Y,\ell}=A_{Y,-\ell}=0$.

If~$W$ has neither exponent~$\ell$ nor~$-\ell$, comparison at these exponents gives
\begin{equation*}
 \mathbf x^+(t)=\alpha t^\ell,\qquad
 \mathbf x^-(t)=\beta t^{-\ell}\,.
\end{equation*}
Both coefficients are nonzero by nonlinearity, so~$Q(\mathbf x(t))$ is constant.
Since~$X$ has a real arc, it is a circle, a contradiction.

Otherwise the same argument at the extremal exponent of~$W$,
using~\eqref{curve:reality}, gives both exponents~$\ell,-\ell$ in opposite coordinates
and~$A_{W,\ell}=A_{W,-\ell}=0$. If~$W_\ell^+\ne0$, the coefficient at~$\ell$
in~\eqref{curve:laurent} gives~$\mathbf x^-(t)(Y_\ell^+-t^{-\ell}W_\ell^+)=0$, which is
impossible. Thus~$W^-$ has only positive exponents and~$W^+$ only negative ones. The
coefficient at~$\ell$ now gives
\begin{equation}\label{curve:pinratio}
 \mathbf x^+(t)=c t^\ell T(t),\qquad T(t)=\mathbf x^-(t),\qquad
 c=Y_\ell^+/W_\ell^-\ne0\,.
\end{equation}
Some positive exponent below~$\ell$ must occur, since otherwise the two targets would be circles.

\guide{The remaining exponents.}
We use the intermediate exponents twice. They first exclude poles
of $T$ away from zero and infinity. We can then compare the extreme
powers in the Laurent polynomials.
For~$0<j<\ell$ put~$p_j=Y_j^+$ and~$q_j=W_j^-$. By~\eqref{curve:laurent} and~\eqref{curve:pinratio},
\begin{equation}\label{curve:mode}
 T(t)\big(p_j-cq_jt^{\ell-j}\big)=A_{Y,j}-A_{W,j}t^{-j}\,.
\end{equation}
We first show that~$T$ has no pole at any~$a\in\C^*$. At such a pole, the leading pole
coefficient on the right of~\eqref{curve:laurent} must vanish identically in~$u$.
Separating positive and negative exponents gives
\begin{equation*}
 Y^+(u)=ca^\ell W^-(u/a),\qquad W^+(u/a)=ca^\ell Y^-(u)\,.
\end{equation*}
Thus~$A_Y(u)=A_W(u/a)$. Choose an exponent~$0<j<\ell$ occurring in either target.
Both~$p_j,q_j$ are then nonzero, the multiplier of~$T$ in~\eqref{curve:mode} has a
simple zero at~$a$, and the right side vanishes there. Their quotient is regular at~$a$,
a contradiction.

Thus~$T$ is a Laurent polynomial. By~\eqref{curve:pinratio}, at any pole of the pin map
the direction is isotropic, since the ratio of the split coordinates tends to zero or
infinity. There is a pole since the map is nonconstant. Let~$r,s$ be the least and
greatest exponents of~$T$. The least exponent of~$\mathbf x^+$ is~$r+\ell$
by~\eqref{curve:pinratio} and~$-s$ by~\eqref{curve:reality}. Thus
\begin{equation}\label{curve:ends}
                         r+s=-\ell\,.
\end{equation}

Let~$j$ be the least positive exponent in either target. We claim that~$j\le\ell/2$.
Otherwise~$0<\ell-j<j$, so the targets have no vector coefficient at~$\ell-j$.
By~\eqref{curve:laurent} the two squared norms have zero coefficient there separately.
But in the target attaining~$j$, the product of its terms of exponents~$\ell$ and~$-j$
is the unique contribution at~$\ell-j$ and is nonzero.

If~$p_j\ne0$, comparison of the lowest exponent in~\eqref{curve:mode} gives~$r\ge-j$.
If~$q_j\ne0$, comparison of the highest gives~$s\le j-\ell$. At least one condition
holds and the inequalities are equivalent by~\eqref{curve:ends}. Thus
\begin{equation*}
                   -j\le r\le s\le j-\ell,\qquad j\le\ell/2\,.
\end{equation*}
It follows that~$r=s=-\ell/2$. By~\eqref{curve:pinratio} the product of the two pin
coordinates in split form is a nonzero constant. Again~$X$ is a circle, contradicting
our choice of supports.
\end{proof}

\subsection{Counting the nonadditive triples}

We count triples on all the chosen surface components at once. In the degree estimates,
the total degree of an algebraic set is the sum of the degrees of its irreducible
components over~$\C$. By B\'ezout's inequality, cutting an irreducible variety by a
hypersurface of degree~$a$ that does not contain it lowers its dimension by one and
multiplies its degree by at most~$a$~\cite[Lemma~2.2]{curve:mp}. Keeping contained
components unchanged and iterating gives a total degree bound of~$\prod_i a_i$ for the
common zero set of equations of degrees~$a_i\ge1$. In particular, this bounds the number
of isolated solutions even when other components have positive dimension.

If~$Z\subset\C^k$ has dimension at most one and total degree~$\Delta$, and~$|A_i|\le m$ for finite sets~$A_i\subset\C$, then
\begin{equation*}
                 \#\big(Z\cap(A_1\times\cdots\times A_k)\big)\le\Delta m\,.
\end{equation*}
Indeed, we slice each curve component by the values of a nonconstant coordinate and use B\'ezout's inequality on the slices.

We shall also need to count the boxes in a real grid visited by a curve. We remove the
grid lines and count connected components of the part of the curve that remains.

\begin{lemma}\label{curve:components}
Let~$H_1,\ldots,H_{k-1}$ and~$g$ be real polynomials in~$k$ variables. Write~$a_i=\deg
H_i\ge1$ and~$b=\deg g$. Suppose that the gradients of the~$H_i$ are independent on
\begin{equation*}
 \mathcal U=\{w\in\R^k\mid H_1(w)=\cdots=H_{k-1}(w)=0,\ g(w)\ne0\}\,.
\end{equation*}
The number of connected components of~$\mathcal U$ is at most
\begin{equation*}
                 \bigg(1+3b+\sum_i a_i\bigg)\prod_i a_i\,.
\end{equation*}
\end{lemma}

\begin{proof}
For a general~$c\in\R^k$, minimize~$|w-c|^2+g(w)^{-2}$ on each connected component. The
sublevel sets in~$\mathcal U$ are compact, since they are bounded and~$|g|$ is bounded
away from zero there. Each component is relatively closed, so the minimum is attained.
At a minimum the determinant with rows
\begin{equation*}
 \nabla H_1(w),\ldots,\nabla H_{k-1}(w),\quad
                  2g(w)^3(w-c)-2\nabla g(w)
\end{equation*}
vanishes, by differentiating along the curve and clearing denominators.

By the rank hypothesis each point of~$\mathcal U$ lies on a unique smooth local complex
curve. Choose one such real point on each irreducible complex component
meeting~$\mathcal U$. At each chosen point, varying~$c$ varies the last row arbitrarily.
Thus by avoiding finitely many affine hyperplanes we ensure that the determinant
vanishes identically on none of these components. Its degree is at most~$1+3b+\sum_i
a_i$, so the stated bound follows from B\'ezout's inequality.
\end{proof}

Our counting argument pairs two triples at the same pin. For fixed second targets, the
first targets then trace a curve as the pin varies. At a given point we will bound how
many of these curves, counted with their pin values, can have the same slope.

\begin{proposition}\label{curve:count}
Let~$f$ be a squarefree real polynomial of degree~$1\le d\le m^{0.005}$ whose
irreducible factors over~$\C$ define supports. Let~$S$ be a set of at most~$m$ smooth
real points of~$f=0$. The number of triples in~$S^3$ lying on nonadditive surface
components of
\begin{equation}\label{curve:system}
                  f(x)=f(y)=f(z)=F(x,y,z)=0
\end{equation}
is~$O(m^2)$, with an absolute implied constant.
\end{proposition}

\begin{proof}
We count pairs of triples with the same pin. First a derivative
test isolates the triples for which the slope comparison works.
Pairs with equal values of the derivative ratio $L$ admit a direct
degree bound. For the others we obtain a lower bound by
Cauchy--Schwarz and an upper bound by counting incidences in a grid.

\guide{Step 1. The derivative test.}
Choose orthonormal coordinates so that the first coordinate separates the points of~$S$,
no line component is vertical and~$f_2\ne0$ on~$S$, where~$f_i$ denotes a partial
derivative. This excludes only finitely many directions. On the corresponding charts
use~$t=x_1$, $u=y_1$ and~$v=z_1$. The tangent derivative on the first support is
\begin{equation*}
 D_t=\partial_{x_1}-\frac{f_1(x)}{f_2(x)}\partial_{x_2}\,,
\end{equation*}
and we define~$D_u,D_v$ on the other supports in the same way. Thus~$F_t=D_t F$, and
likewise for~$F_u,F_v$. On~$F_t F_u F_v\ne0$ write~$u=\phi(t,v)$ locally, so
\begin{equation*}
             \phi_t=-F_t/F_u,\qquad \phi_v=-F_v/F_u\,.
\end{equation*}
On this graph, in the independent variables~$t,v$, define
\begin{equation}\label{curve:derivatives}
             L=\partial_t\log(\phi_t/\phi_v)\,.
\end{equation}
We use logarithmic derivatives as quotients, also for negative real ratios. Both~$L$
and~$L_v$ are rational functions of the original coordinates with numerator and
denominator degrees~$O(d)$. Indeed on the graph the partial derivatives in~$t,v$ act on
ambient functions by~$D_t-(F_t/F_u)D_u$ and~$D_v-(F_v/F_u)D_u$. We use only a fixed
number of rational operations and differentiations starting from the chart derivatives.
All denominators are nonzero on the indicated open set.

If~$L_v$ vanished identically on one of the nonadditive components, then on a small
complex bidisc we could integrate~\eqref{curve:derivatives} to
obtain~$\phi_t/\phi_v=A(t)B(v)$. Changing variables by~$T'(t)=A(t)$ and~$V'(v)=1/B(v)$
gives~$\phi_T=\phi_V$, so locally~$\phi=G(T+V)$ with~$G'\ne0$. Applying~$G^{-1}$ to~$u$
gives~\eqref{curve:additive}, a contradiction.

The surface components in~\eqref{curve:system} have total degree at most~$2d^3$. On each
nonadditive component the zero sets of the three first derivatives and of~$L_v$, after
clearing denominators, have dimension at most one. Their union on these components has
total degree~$O(d^4)$, by intersecting with each numerator separately. Discarding these
triples therefore costs~$O(d^4m)$ by the slicing bound. Let~$J$ count the remaining
triples.

\guide{Step 2. Pairs at a common pin.}
At fixed~$x$ the equations in~$y,z$ give a smooth local curve with parameter~$v$.
Since~$L_v\ne0$, prescribing~$L$ isolates the solution. The four equations have degrees
at most~$d,d,2,O(d)$, including the equation for~$L$ with denominators cleared. By
B\'ezout's inequality, each triple has~$O(d^3)$ partners with the same~$x$ and~$L$,
counting itself.

Let~$W$ count ordered pairs of the remaining triples~$(x,y,z)$ and~$(x,y',z')$ at the
same pin with unequal values~$L,L'$. By Cauchy--Schwarz on the pins, for an absolute
constant~$C$ we have
\begin{equation}\label{curve:pairlower}
                      W\ge J^2/m-Cd^3J\,.
\end{equation}
Write~$b=(y,y')$ and~$p=(z,z')$, and represent each pair in the plane by its first
coordinates~$(u,u')$ or~$(v,v')$. These representations are injective on the samples. In
counting the tuples~$(x,y,z,y',z')$ we retain the multiplicity in~$x$.

\guide{Step 3. Two bounds using slopes.}
At fixed~$p$ the local graphs~$u=\phi(t,v)$ and~$u'=\psi(t,v')$ give a curve in
the~$(u,u')$-plane with nonzero finite slope~$\sigma=\psi_t/\phi_t$. We now hold~$b$
fixed and vary~$t$. Since~$dv/dt=-\phi_t/\phi_v$ at fixed~$u$, we have
\begin{equation*}
 \left.\frac{d}{dt}\log\phi_t\right|_u
       =\frac{\phi_{tt}}{\phi_t}-\frac{\phi_{tv}}{\phi_v}=L\,.
\end{equation*}
Taking the difference for the two graphs gives
\begin{equation}\label{curve:slope}
                 \left.\frac{d\sigma}{dt}\right|_{u,u'}
                   =\sigma(L'-L)\ne0\,.
\end{equation}

For fixed~$b$ the tuple lies on the curve in~$x,z,z'$ defined by
\begin{equation}\label{curve:tuple}
 f(x)=f(z)=f(z')=F(x,y,z)=F(x,y',z')=0\,.
\end{equation}
It has local parameter~$t$ since~$\phi_v,\psi_{v'}\ne0$. Prescribing~$\sigma$ isolates
the tuple by~\eqref{curve:slope}. This is one further equation of degree~$O(d)$, so
there are~$O(d^4)$ tuples at fixed~$b,\sigma$.

Next fix~$p,\widetilde p$. Consider two tuples with these respective values, a
common~$b$ and different slopes in the~$(u,u')$-plane. In that plane the tangent vectors
are~$(\phi_t,\psi_t)$ and~$(\widetilde\phi_{\widetilde t},\widetilde\psi_{\widetilde
t})$. Their determinant is nonzero, so the two germs meet transversely. On either germ
we recover its pin locally from~$u$ because the derivative with respect to the pin
parameter is nonzero. Thus the solution in~$x,\widetilde x,y,y'$ is isolated among the
solutions of four support equations and four quadratic equations. B\'ezout's inequality
gives at most~$16d^4$ such pairs, summed over~$b$. This remains true for~$p=\widetilde
p$, since we use distinct variables for the two pins.

\guide{Step 4. A rectangular grid.}
For an integer~$1\le R\le m$ divide each axis of the~$(v,v')$-plane into at most~$R$
intervals, each containing at most~$\lceil m/R\rceil$ first coordinates from~$S$. Choose
the cuts to avoid the sample. In a box~$\Omega$ let~$m_\Omega$ be the number of
pairs~$p$ and~$h_\Omega$ the number of pairs~$b$ occurring in tuples counted by~$W$
with~$p$ in the box. We have
\begin{equation*}
 \sum_\Omega m_\Omega\le m^2,\qquad
 m_\Omega\le 4m^2/R^2,\qquad
 \sum_\Omega m_\Omega^2\le4m^4/R^2\,.
\end{equation*}

To bound~$H=\sum_\Omega h_\Omega$, fix~$b$ and count the boxes met by the real
curve~\eqref{curve:tuple}. Restrict to the smooth support charts with the two
derivatives in~$v,v'$ nonzero, and remove the inverse images of the grid lines. The five
gradients of~\eqref{curve:tuple} are independent there, by first restricting to the
support charts and then differentiating the last two equations in~$v,v'$. The product of
the required nonzero factors, including the linear factors for the cuts, has
degree~$O(d+R)$. By Lemma~\ref{curve:components} the remaining real curve
has~$O(d^3(d+R))$ connected components, each mapping to just one box. Since there are at
most~$m^2$ choices of~$b$,
\begin{equation}\label{curve:boxes}
                      H\ll m^2d^3(d+R)\,.
\end{equation}

Let~$W_\Omega$ count the tuples in a box, and~$k_b$ the number of these tuples for
each~$b$. In~$\sum_b k_b^2$ we count the pairs of equal slope by the first bound of
Step~3 and the pairs of different slopes by the second. Thus
\begin{equation*}
 W_\Omega^2\le h_\Omega\sum_b k_b^2
       \ll d^4 h_\Omega(W_\Omega+m_\Omega^2)\,.
\end{equation*}
Solving this quadratic inequality and applying Cauchy--Schwarz over the boxes gives
\begin{equation*}
 W\ll\sum_\Omega\big(d^4 h_\Omega+d^2m_\Omega\sqrt{h_\Omega}\big)
    \ll d^4H+d^2(m^2/R)\sqrt H\,.
\end{equation*}
Take~$R=\lceil m^{2/3}d^{-7/3}\rceil$, so that~$d\le R\le m$ by the degree hypothesis.
Then~\eqref{curve:boxes} gives~$H\ll m^{8/3}d^{2/3}$, and both terms in the bound
for~$W$ are~$O(m^{8/3}d^{14/3})$. From~\eqref{curve:pairlower} we obtain~$J\ll
d^3m+d^{7/3}m^{11/6}$. Restoring the triples discarded in Step~1 gives a total of
\begin{equation*}
 O\big(d^4m+d^3m+d^{7/3}m^{11/6}\big)=O(m^2)\,,
\end{equation*}
since~$d\le m^{0.005}$.
\end{proof}

\subsection{Counting distinct distances}

We now restrict to one of the three types of supports. This leaves a positive proportion
of the points and ensures that the exceptional pairs of targets have bounded
multiplicity at each pin.

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Let~$f$ be the squarefree part of the defining polynomial and~$d=\deg f$. Remove all
singular points of~$f=0$, including intersections of different components. There are at
most~$d(d-1)$ by B\'ezout's inequality with a general directional derivative of~$f$.
Indeed, modulo any irreducible factor this derivative is the product of the other
factors and the derivative of that factor, which is nonzero in a general direction.

At every remaining real point the unique complex component is fixed by conjugation, so
it is defined over~$\R$ and contains a smooth real arc. Discard also the at most~$d$
points that are centres of circle components.

Of the three sets of remaining points on lines, on circles and on nonlinear noncircular
supports, take a largest one, denoted by~$S$. For all sufficiently large~$m$ we
have~$|S|\gg m$, since~$d^2\le m^{0.01}$. In either nonlinear case keep every ordered
pair of distinct points of~$S$.

For lines keep only the pairs whose two supporting lines are not perpendicular. If~$a,b$
are the populations in two perpendicular directions, the number of discarded pairs
between them is~$2ab\le(a+b)^2/2$. Summing over the disjoint pairs of perpendicular
directions, we discard at most~$|S|^2/2$ pairs. In every case we keep~$\gg m^2$ pairs.

\pagebreak[3]
\guide{Counting the third point.} For a retained pair~$(x,y)$ count the targets~$z$ for which~$(x,z)$ is retained
and~$|x-y|=|x-z|$, including~$z=y$. In the line case the line of~$y$ and its reflection
in the line of~$x$ give at most four choices in total. All other choices satisfy
Lemma~\ref{curve:lines}.

In the circle case the circle of~$y$ gives at most two choices since~$x$ is not its
centre. Other choices lie on nonadditive components by Lemma~\ref{curve:nonlinear}. For
nonlinear noncircular supports this lemma applies to every~$z\ne y$, including targets
on the same support.

Apply Proposition~\ref{curve:count} to the product of the distinct irreducible factors
supporting~$S$. At each triple the three support factors are locally unique and smooth,
so the surface components just considered are components of~\eqref{curve:system}. We
obtain~$O(m^2)$ triples in total after adding the bounded number of choices per retained
pair.

\guide{From triples to distances.} For~$x\in S$ and~$\rho>0$ let~$k_{x,\rho}$ count the retained targets at distance~$\rho$
from~$x$. Summing over the nonempty circles and applying Cauchy--Schwarz, we obtain
\begin{equation*}
 m^4\ll\Big(\sum_{x,\rho} k_{x,\rho}\Big)^2
 \le\Big(\sum_{x\in S}D_x(P)\Big)\sum_{x,\rho}k_{x,\rho}^2
 \ll m^3\max_{x\in P}D_x(P)\,.
\end{equation*}
For bounded~$m\ge2$ each pin determines at least one positive distance, which completes the proof.
\end{proof}
\section*{Provenance and review status}
This manuscript was prepared with substantial assistance from ChatGPT
(OpenAI) in exploring proof strategies, deriving estimates and drafting
and revising the text. The candidate proof has not undergone independent
peer review. Earlier versions of this work are recorded on
\href{https://www.proofforum.org/abs/PF:2026.000053/v1}{ProofForum (PF:2026.000053, v1)}
and \href{https://doi.org/10.5281/zenodo.25308763}{Zenodo (doi:10.5281/zenodo.25308763)}.

\pdfbookmark[1]{References}{pinnedrefs}

\end{document}